\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=1in,bottom=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={On the growth of rectangular partial sums of multiple Fourier series},pdfauthor={Mark Lewko}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\WW}{\mathcal W}
\newcommand{\Om}{\Omega}
\newcommand{\wh}{\widehat}
\newcommand{\md}{\mathfrak m}
\newcommand{\den}{\operatorname{dens}}
\newcommand{\FF}{\mathcal F}
\newcommand{\smhead}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[2]
\title{On the growth of rectangular partial sums\\ of multiple Fourier series}
\author{Mark Lewko}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In 1971 Fefferman showed that the classical bound for the almost
everywhere growth of rectangular partial sums of multiple Fourier
series is sharp in even dimensions and left the question open in
odd dimensions. We show that his example gives the correct order
of growth in all dimensions. Let $M_N f$ denote the maximum of the
absolute values of the rectangular partial sums of $f$ with each
index at most $N$. We prove that $M_N f(x)=o((\log N)^m)$ almost
everywhere for $f\in L^2(\mathbb T^d)$, where $m=\lfloor d/2\rfloor$,
and that $\|M_N\|_{2\to2}\asymp_d(\log N)^m$.
As applications we characterize the Weyl multipliers of the form
$W(k)=v(\max_i|k_i|)$ and the $L^2$ moduli of continuity which
imply almost everywhere convergence over rectangles.
\end{abstract}

\section{Introduction}

Let $\T:=\R/\Z$ be equipped with normalized Lebesgue measure
and write $e(t):=e^{2\pi i t}$. For $f\in L^2(\T^d)$
and $n=(n_1,\ldots,n_d)$ with $n_i$ nonnegative integers we let
\[
 S_n f(x):=\sum_{\substack{k\in\Z^d\\ |k_i|\le n_i,\ 1\le i\le d}}
                   \wh f(k)e(k\cdot x)
\]
denote the corresponding rectangular partial sum of the Fourier
series of $f$. We are interested in the growth of the $L^2$ norm
of the maximal partial sum operator ($N\ge2$)
\begin{equation}\label{maxop}
              M_N f(x):=\max_{n_1,\ldots,n_d\le N}|S_n f(x)|.
\end{equation}

In 1966 Carleson \cite{C} proved that the Fourier series of a
function in $L^2(\T)$ converges almost everywhere. Hunt \cite{H}
extended this result to $L^p(\T)$ for $p>1$. There are two
natural ways of generalizing this theorem to higher dimensions.
One can ask for almost everywhere convergence of $S_n f$ to $f$
as $n_1=\cdots=n_d\to\infty$ (convergence over cubes) or as
$\min_i n_i\to\infty$ (convergence over rectangles, also called
convergence in the sense of Pringsheim).

For cubes the result was proved by Tevzadze \cite{T} in the
case $d=p=2$ and independently by Fefferman \cite{FC} and
Sj\"olin \cite[Section 6]{S} for all $d\ge2$ and $p>1$.
In the case of rectangles, Fefferman \cite{F} showed in 1971
that there exists a continuous function of two variables whose
rectangular partial sums are unbounded at every point.

At the end of the same paper Fefferman \cite[p.~194]{F}
considered the growth of these partial sums. He observed that
Zygmund's proof \cite[Chapter XIII, Theorem~1.2]{Zyg} of the
Kolmogorov--Seliverstov--Plessner theorem \cite{KS,Pl} extends
to several variables and gives, for $f\in L^2(\T^d)$,
\begin{equation}\label{classical}
             M_N f(x)=o((\log N)^{d/2})\qquad\text{almost everywhere}.
\end{equation}
In one dimension Carleson's theorem gives $M_N f(x)=O(1)$ almost
everywhere. In two dimensions Fefferman showed that one cannot
replace $\log N$ in \eqref{classical} by any function of smaller
order.

To see where the logarithm comes from, consider the following
version of Fefferman's example. Taking $f_N(x,y)=e(Nxy)$ on
the unit square and $n_1=\lfloor Ny\rfloor$, $n_2=\lfloor Nx\rfloor$,
one obtains $|S_{n_1,n_2}f_N(x,y)|\gtrsim \log N$ on a set of
measure bounded below independently of $N$. The point of this
choice of $n_1$ and $n_2$ is to cancel the linear terms in the phase
up to a bounded error. The remaining mixed term gives rise to a
harmonic sum. See Nikishin \cite[pp.~359--360]{N} and Lacey
\cite[Lemma 9.18]{L}. We give a polynomial version of this
example in Section~\ref{example}.

Taking a product of $m=\lfloor d/2\rfloor$ copies of this example,
as Fefferman observed, gives one factor of $\log N$ for each pair
of variables. Indeed, for $f(x)=\prod_{j=1}^m f_N(x_{2j-1},x_{2j})$
we have
\[
 M_N f(x)=\prod_{j=1}^m M_N f_N(x_{2j-1},x_{2j})
\]
since the indices in different pairs can be chosen independently.
If $d$ is odd this function is independent of the last variable.

For comparison we recall the $TT^*$ argument giving the upper
bound $\|M_N\|_{2\to2}\lesssim_d(\log N)^{d/2}$.
Let $n_1(x),\ldots,n_d(x)\le N$ be
measurable choices of the indices and set $Tf(x):=S_{n(x)}f(x)$.
It suffices to bound $\|T\|_{2\to2}$ uniformly in these choices.
By orthogonality the kernel of $TT^*$ is
\[
 K(x,y)=\prod_{i=1}^d
       \sum_{|k_i|\le\min(n_i(x),n_i(y))}
                      e(k_i(x_i-y_i)).
\]
The $i$th factor is bounded in absolute value by a constant times
$\min(N,|x_i-y_i|^{-1})$, where $|x_i-y_i|$ denotes distance
on $\T$. Thus by Schur's test
\[
 \|T\|_{2\to2}^2=\|TT^*\|_{2\to2}
       \lesssim_d\left(\int_0^{1/2}\min(N,t^{-1})\,dt\right)^d
       \lesssim_d(\log N)^d.
\]

The argument in Section~\ref{applications} shows how to deduce
\eqref{classical} from this estimate. Combining the two bounds gives
\begin{equation}\label{gap}
  (\log N)^{\lfloor d/2\rfloor}\lesssim_d
          \|M_N\|_{2\to2}\lesssim_d(\log N)^{d/2}.
\end{equation}

For even $d$ the two estimates agree. For odd $d$ Fefferman
\cite[p.~194]{F} pointed out that his example leaves open the
question of the correct exponent in \eqref{classical}. Already
in three dimensions it was unclear whether one could improve on
the lower bound of $\log N$ obtained by taking a function of
only two variables. We prove that the lower bound in \eqref{gap} is sharp.

\begin{theorem}\label{main}
Let $d\ge2$ and $m=\lfloor d/2\rfloor$. For $N\ge2$ we have
\begin{equation}\label{sharp}
                     \|M_N\|_{2\to2}\asymp_d(\log N)^m.
\end{equation}
Moreover, for every $f\in L^2(\T^d)$,
\begin{equation}\label{normalized}
 \left\|\sup_{N\ge2}\frac{M_N f}{(\log N)^m}\right\|_2
        \lesssim_d\|f\|_2,\qquad
 M_N f(x)=o((\log N)^m)\quad\text{almost everywhere}.
\end{equation}
For any positive $w(N)=o((\log N)^m)$ there is a real continuous
function $f$ on $\T^d$ for which
$\limsup_{N\to\infty} M_N f(x)/w(N)=\infty$ at every point.
\end{theorem}

We mention two refinements of the classical bound. In two
dimensions Sj\"olin \cite[Theorem~7.1]{S} proved that for $f\in
L^p(\T^2)$, $p>1$, one has
\[
 S_{n_1,n_2}f(x)=o(\log\min(n_1,n_2))\quad\text{almost everywhere
 as }\min(n_1,n_2)\to\infty.
\]
In higher dimensions a result of M\'oricz \cite[Theorem~1]{M}
gives an $L^2$ maximal inequality with the individual factors
$\sqrt{\log(2+n_i)}$ in place of $\sqrt{\log N}$ in each
coordinate. See \cite[(2.15)]{BBG} for this formulation and
Bloshanskii \cite[Section~5]{B} for a discussion of the almost
everywhere estimates.

\smhead{Weyl multipliers}
A positive weight $W$ on $\Z^d$, nondecreasing in each $|k_i|$,
is called a Weyl multiplier for rectangular convergence if
\[
                 \sum_{k\in\Z^d}|\wh f(k)|^2 W(k)<\infty
\]
implies that $S_n f$ converges to $f$ almost everywhere.
Sj\"olin \cite[Theorem 7.2]{S} proved that
$\log^2(2+\min(|k_1|,|k_2|))$ is a Weyl multiplier in two
dimensions. Nikishin \cite[Theorem 4]{N} used Fefferman's
example to show that every such multiplier dominates this one
up to a constant.

In higher dimensions let $k_1^*\ge\cdots\ge k_d^*$ denote the
decreasing rearrangement of $|k_1|,\ldots,|k_d|$ and set
\[
 W_1(k)=\prod_{i=1}^d\log(2+|k_i|),\qquad
 W_0(k)=\prod_{i=1}^m\log^2(2+k_{2i}^*).
\]
It follows from the work of M\'oricz \cite{M} that $W_1$ is a
Weyl multiplier. For a discussion of earlier work of Kaczmarz
\cite{K} and Kojima \cite{Ko} on this problem see Bloshanskii,
Bloshanskaya and Grafov \cite[Section 1]{BBG}. In 1991 Bloshanskii
\cite[Theorem 1]{B} proved that every Weyl multiplier dominates
$W_0$ up to a constant and suggested that $W_0$ itself is a
Weyl multiplier.

Restricting attention to the diagonal $k=(N,\ldots,N)$, we have
$W_1(k)=\log^d(2+N)$ and $W_0(k)=\log^{2m}(2+N)$. Thus, as
observed by Bloshanskii \cite{B}, the two estimates agree on
the diagonal for $d$ even and differ by a factor of $\log(2+N)$
for $d$ odd. As an application of Theorem~\ref{main} we obtain
a characterization of the Weyl multipliers which depend only
on $|k|_\infty:=\max_i|k_i|$.

\begingroup
\binoppenalty=10000 \relpenalty=10000
\begin{theorem}\label{weyl}
For $d\ge2$ and $m=\lfloor d/2\rfloor$,
\begin{equation}\label{fullweight}
 \left\|\sup_n |S_n f|\right\|_2^2
 \lesssim_d\sum_{k\in\Z^d}|\wh f(k)|^2\log^{2m}(2+|k|_\infty).
\end{equation}
A positive nondecreasing $v$ gives a Weyl multiplier $v(|k|_\infty)$
if and only if $v(N)\gtrsim_{d,v}\log^{2m}(2+N)$. If this condition
fails there is a real continuous function satisfying the weighted
square summability condition whose rectangular partial sums are
unbounded at every point as $\min_i n_i\to\infty$.
\end{theorem}
\endgroup

The necessity of the condition on $v$ follows immediately from
Bloshanskii's theorem. We include a proof since a modification
of the construction will be used in the proof of Theorem~\ref{modulus}.
Theorem~\ref{weyl} leaves open the question of whether $W_0$
is a Weyl multiplier in general. For instance, in three
dimensions we obtain the Weyl multiplier $\log^2(2+k_1^*)$,
whereas Bloshanskii's proposed multiplier is $\log^2(2+k_2^*)$.

\smhead{Moduli of continuity}
One can also ask how much smoothness suffices to ensure almost
everywhere convergence over rectangles. Let
\[
 \omega_p(f,t):=\sup_{|h|_\infty\le t}\|f(\cdot+h)-f\|_p
\]
denote the $L^p$ modulus of continuity of $f$.
Zhizhiashvili \cite{Z} proved in 1975 that the condition
$\omega_2(f,t)\lesssim(\log(1/t))^{-d/2-\epsilon}$ for some
$\epsilon>0$ suffices for almost everywhere rectangular convergence.
In the opposite direction, Bahbuh and Nikishin \cite{BN} used
Fefferman's construction to obtain divergence on a set of positive
measure with $\omega_\infty(f,t)\lesssim 1/\log(1/t)$ in dimension
two. In dimension $2m$, Bakhvalov \cite{Ba} obtained everywhere
divergence with $\omega_\infty(f,t)\lesssim(\log(1/t))^{-m}$,
even for rectangles satisfying $\max_i n_i\le\lambda\min_i n_i$
for a fixed $\lambda>1$. Taking the function independent of one
more variable gives the same example in dimension $2m+1$.
Dyachenko \cite[p.~41]{D} pointed out the resulting gap of half
a logarithm in odd dimensions.

More recently Goginava \cite{G1,G2} considered the endpoint
of Zhizhiashvili's result. In particular, he showed in
\cite[Theorem 1.1]{G2} that it suffices to have
$\int_0^{1/2}\omega_2(f,t)^2(\log(1/t))^{d-1}\,dt/t<\infty$.
We show that the exponent $d-1$ can be reduced to $d-2$ in
odd dimensions and obtain the following characterization.

\begin{theorem}\label{modulus}
Let $\omega$ be nonnegative, nondecreasing and subadditive, with
$\omega(t)\to0$ as $t\to0$. Let $d\ge2$ and $m=\lfloor d/2\rfloor$.
The rectangular partial sums of every $f\in L^2(\T^d)$ satisfying
$\omega_2(f,t)\lesssim_f\omega(t)$ converge to $f$ almost everywhere
if and only if
\begin{equation}\label{dini}
       \int_0^{1/2}\omega(t)^2\left(\log\frac1t\right)^{2m-1}
                                      \frac{dt}{t}<\infty.
\end{equation}
If the integral diverges one can take the counterexample to be
real and continuous with unbounded rectangular partial sums at
every point as $\min_i n_i\to\infty$.
\end{theorem}

For example, almost everywhere convergence holds for every
function satisfying
\[
        \omega_2(f,t)\lesssim_f
        (\log(1/t))^{-m}(\log\log(1/t))^{-\beta}
\]
for all sufficiently small $t$ if and only if $\beta>1/2$.
The distinction between the $L^2$ and uniform moduli of
continuity is important here. In two dimensions Oskolkov
\cite[Theorem 5]{O} proved almost everywhere convergence
under the uniform condition
$\omega_\infty(f,t)=o(1/(\log(1/t)\log\log\log(1/t)))$.
We return to this distinction in Section~\ref{applications}.

\smhead{Outline of the proof}
We first describe the argument in three dimensions. In this
case one can already improve on \eqref{gap} without using
any time-frequency analysis. In Sections~\ref{kernel} and~\ref{short}
we give a self-contained proof of the estimate
\[
                    \|M_N\|_{2\to2}\lesssim (\log N)^{3/2-1/40}
                    \qquad(d=3).
\]
The particular saving of $1/40$ is unimportant. We include this
argument since it illustrates the main combinatorial observation
used in the proof of the sharp estimate.

In the notation above we need to bound the norm of $TT^*$ by
$O((\log N)^2)$ in place of $O((\log N)^3)$ to obtain the sharp
estimate in three dimensions. On expanding the differences
of exponentials as in Section~\ref{kernel}, at least two of the
three frequencies are evaluated at the same point, say $x$.
We estimate the third kernel in absolute value. The choice
of the smaller index in this variable imposes a restriction
of the form $q(y)<r(x)$ on the two remaining variables.
The difficulty is to exploit cancellation in these variables
in the presence of this restriction.

To see why it is useful to have two variables, let $A$ be a set
of measure $\eta$ in the unit square. The set of rows on which
$A$ has density at least $\alpha$ has measure at most
$\eta/\alpha$, and similarly for the columns. Thus the measure
of the points of $A$ for which both densities are at least
$\alpha$ is at most $(\eta/\alpha)^2$. If $\eta\ll\alpha^2$,
then for most points of $A$ we have a choice of a direction
in which the density is small. Applying this observation to
sets of the form $\{x:r(x)\in E\}$, with $E$ an interval, allows
us to approximate the condition $q(y)<r(x)$ using two lists of
cuts. A cut from the first list can be kept fixed as we sum in
the first variable, and similarly for the second.

In dimension $2m+1$ the same argument leaves $m+1$ coordinates and
$m$ comparisons. We regard the values in each comparison as ranks.
The main combinatorial observation is that an interval containing
enough mass in one rank coordinate can be cut in all but at most
one of the $m+1$ spatial directions. Thus for a product of $m$
intervals there is a common direction. We need the cuts to
change infrequently as we vary the spatial scale in this direction.
Lemma~\ref{ranklemma} in Section~\ref{ranks} gives the precise
counting estimate.

We apply Lemma~\ref{ranklemma} twice. The first application,
together with an estimate for modulated Haar sums
(Lemma~\ref{haarline}) and the Hausdorff--Young inequality, gives
the exponent $m+1/4$ in place of $m+1/2$. We give this argument
at the end of Section~\ref{graphsect}.

To obtain the remaining saving we apply Lemma~\ref{ranklemma}
to the input function. Here we have a collection of functions
obtained by restricting the input to various boxes of ranks.
The difficulty is that the choice of function can vary from
tile to tile. Applying a one-dimensional estimate to each of
these functions separately would introduce a loss depending
on the number of functions. We avoid this loss by selecting
trees simultaneously for all the functions. This argument
uses ideas from Fefferman's proof of Carleson's theorem \cite{FP},
the proof of Lacey and Thiele \cite{LT} and the variation norm
theorem of Oberlin, Seeger, Tao, Thiele and Wright \cite{V}.
We give the estimates we need in Sections~\ref{trees}--\ref{sumsect}.
Section~\ref{short} may be skipped in reading the proof of the sharp
estimate, which resumes in Section~\ref{packets}. The applications
in Section~\ref{applications} use only the finite estimate and
Fefferman's example.

Throughout, $X\lesssim Y$ means $X\le CY$. Constants may depend
on the dimension and on fixed exponents. Logarithms are natural
unless a base is specified.

\smhead{Acknowledgments and AI usage}
ChatGPT contributed substantially to the mathematical arguments
in this paper, including the proofs of the upper bounds and the
construction in Theorem~\ref{modulus}. It was also used to search
the literature, check the arguments and write the manuscript.
The proofs have not been independently verified.

\section{Fefferman's example}\label{example}

We give a finite version of Fefferman's construction \cite{F}. It will
be convenient to have a single polynomial which works at every point.
For integer vectors $a,b$ with $0\le a_i<b_i$, let
\[
 \Delta_{a,b}f(x):=\sum_{\substack{k\in\Z^d\\ a_i<|k_i|\le b_i,\ 1\le i\le d}}
               \wh f(k)e(k\cdot x).
\]
This is a signed sum of $2^d$ rectangular partial sums with
indices $n_i\in\{a_i,b_i\}$.

\begin{lemma}\label{finite}
There is an integer $C_d$ such that for each sufficiently large
power of two $Q$ there is a real trigonometric polynomial $F_Q$ with
$\|F_Q\|_\infty\le1$ and spectrum in
$\{k:2Q\le |k_i|\le C_dQ,\ 1\le i\le d\}$, satisfying
\begin{equation}\label{every}
      \max_{2Q\le a_i<b_i\le C_dQ}
                |\Delta_{a,b}F_Q(x)|\gtrsim_d(\log Q)^m
          \qquad\text{for every }x\in\T^d .
\end{equation}
\end{lemma}

\begin{proof}
Let $K_Q$ be the Fej\'er kernel with Fourier coefficients
$w_a=(1-|a|/Q)_+$. We interpolate the values of $e(Qxy)$
on a $Q$ by $Q$ grid by setting
\[
 P_Q(x,y)=Q^{-2}\sum_{r,s=0}^{Q-1}
       e(rs/Q) K_Q(x-r/Q)K_Q(y-s/Q).
\]
Positivity and $\sum_r K_Q(x-r/Q)=Q$ give $\|P_Q\|_\infty\le1$.
Summing in $r$ first gives
\[
             \wh P_Q(a,b)=Q^{-1}w_a w_b e(-ab/Q).
\]
Thus we can see the cancellation in Fefferman's example directly
on the Fourier side.

For $x,y\in[1/4,1/2]$ write $Qx=B+\beta$ and $Qy=A+\alpha$
with integer parts $B,A$. Take $a=A-u$, $b=B-v$, where
$0\le u,v<H=Q/8$. The choice of $A,B$ gives
\[
 ax+by-ab/Q=Ax+By-AB/Q-(uv+u\beta+v\alpha)/Q.
\]
On omitting the weights and a factor of modulus one, the sum is
\begin{equation}\label{harmonic}
 Q^{-1}\sum_{u,v=0}^{H-1}e(-(uv+u\beta+v\alpha)/Q)
 =\frac{\log Q}{2\pi i}+O(1).
\end{equation}
Indeed the contribution from $u=0$ is bounded by one. Summing
the geometric series in $v$ for $u\ge1$ gives
\[
 \sum_{u=1}^{H-1}
 e(-u\beta/Q)\frac{1-e(-(u+\alpha)/8)}
                    {Q(1-e(-(u+\alpha)/Q))}.
\]
Replacing the first exponential by one and the reciprocal denominator
by $1/(2\pi i(u+\alpha))$ costs $O(1)$ in total. The oscillating
harmonic sum is bounded by summation by parts.

On these intervals $1/w_a$ and $1/w_b$ are increasing and bounded
by two. Each is a positive combination of indicators of terminal
intervals with sum of coefficients at most two. It follows from
\eqref{harmonic} that some subrectangle of the original weighted
sum has absolute value $\gtrsim\log Q$.

Put $P(x)=\prod_{i=1}^m P_Q(x_{2i-1},x_{2i})$, independent of
$x_d$ when $d$ is odd. At every point of
$[1/4,1/2]^{2m}\times\T^{d-2m}$ there is a projection of $P$
onto a box of frequencies in $[0,Q)^d$ of absolute value
$\gtrsim_d(\log Q)^m$. In an unused coordinate take the singleton
$\{0\}$. Choose $y_1,\ldots,y_s$ so that the translates by
$y_l$ of this set of points cover $\T^d$, with $s$ depending
only on $d$.

We place the translates in disjoint frequency intervals. To obtain
a real function we use three frequencies for each translate.
Write $\theta=4Q\sum_i x_i$ and set
\[
 F_Q(x)=\frac1{3s}\operatorname{Re}\sum_{l=1}^s
 P(x-y_l)e((3l-2)\theta)\big(1+e(\theta)+i e(2\theta)\big).
\]
Each positive translate with modulation $e(j\theta)$ lies in
$[(4j-1)Q,(4j+1)Q]^d$. The reflected translates lie in the
opposite cubes. Thus the asserted support holds with $C_d=12s+2$.

Fix $x$ and choose a translate for which the preceding projection
has large value $Z$. By shifting its box to each of the three
frequencies and using $\Delta_{a,b}$ we obtain, up to $1/(3s)$,
\[
     \operatorname{Re} Z',\quad
     \operatorname{Re}(e(\theta)Z'),\quad
     \operatorname{Re}(i e(2\theta)Z'),\qquad
             Z'=e((3l-2)\theta)Z .
\]
Here the absolute frequency cutoffs keep the reflected box as well.
The sines of the two successive differences of arguments are
$\sin(2\pi\theta)$ and $\cos(2\pi\theta)$. One has modulus at least
$1/\sqrt2$, so at least one of the three real parts has modulus
$\gtrsim |Z|$. This proves \eqref{every}.
\end{proof}

Taking $Q$ comparable to $N$ with $C_dQ\le N$ proves the lower
bound in \eqref{sharp}. In fact the lemma gives the same lower
bound with the $L^\infty$ norm on the input and the infimum
over all points on the output.

\smhead{Sharpness in Theorems~\ref{main} and~\ref{weyl}}
For the function $w$ in Theorem~\ref{main}, choose a sequence of
powers of two $Q_l$ so large that $Q_{l+1}>C_dQ_l$ and
$w(C_dQ_l)\le 2^{-2l}(\log Q_l)^m$. Set
$f=\sum_{l\ge1}2^{-l}F_{Q_l}$. This series converges uniformly.
For each $l$ the differences in \eqref{every} annihilate all the
other polynomials. Consequently $M_{C_dQ_l} f(x)/w(C_dQ_l)
\gtrsim_d 2^l$ at every point.

For Theorem~\ref{weyl}, if the lower bound on $v$ fails, we may
choose the $Q_l$ with the same separation and
\[
       v(C_dQ_l)\le 2^{-4l}(\log Q_l)^{2m},\qquad
             (\log Q_l)^m\ge 2^{2l}.
\]
Indeed take arbitrarily large $N$ where the ratio of $v(N)$ to
$\log^{2m}(2+N)$ is arbitrarily small, and use the largest power
of two $Q$ with $C_dQ\le N$. Now take
\[
                    f=\sum_{l\ge1}\frac{2^l}{(\log Q_l)^m}F_{Q_l}.
\]
Again $f$ is continuous. By disjointness the weighted sum is
bounded by $\sum_l 2^{-2l}$. At each point some partial sum
with all indices between $2Q_l$ and $C_dQ_l$ has absolute value
$\gtrsim_d 2^l$, as desired.

\section{The kernel of a linearization}\label{kernel}

We begin the proof of the upper bound in \eqref{sharp}. Write $L=\log(2+N)$.
A measurable choice of the indices in \eqref{maxop} gives a linear
operator. It suffices to prove an estimate uniform in this choice,
since the maximum is over a finite set.

By separating the frequency orthants, reflecting coordinates and translating
the negative frequency indices by one, it suffices to use sums over
$0\le j_i<a_i(x)$, with arbitrary measurable integer cutoffs
$0\le a_i\le N+1$. In a reflected negative coordinate write the original
index as $-1-j_i$ to obtain this convention. Denote the resulting operator by $T$.
Let $D_a(t)=\sum_{0\le j<a}e(jt)$, including $D_0=0$. The kernel of $TT^*$ is
\[
 \prod_{i=1}^d D_{\min(a_i(x),a_i(y))}(x_i-y_i).
\]
In $r$ dimensions the corresponding operator has norm $O_d(L^{r/2})$
before squaring, by Schur's test and
$|D_a(t)|\lesssim\min(N+1,1/|t|)$, where $|t|$ is distance to $0$ on $\T$.
The same bound holds for an operator on all $d$ coordinates if only $r$ of
the cutoffs vary. Indeed, project first in the fixed coordinates and apply
the $r$-dimensional bound on each slice.

This proves the required upper bound for even $d$. Henceforth let
$d=2m+1$, $m\ge1$, and put $k=m+1$. Write
\[
 A=\tfrac12(D_a+D_b),\quad
 B=\sgn(a-b)(D_a-D_b),\quad
 D_{\min(a,b)}=A-\tfrac12 B.
\]
Here $a=a_i(x)$ and $b=a_i(y)$, and all three kernels are
evaluated at $x_i-y_i$. The factor $B$ vanishes when $a=b$.
Retaining this cancellation will be important for the next step. Put
$X=\|T\|_{2\to2}$. We claim that
\begin{equation}\label{red}
 X^2\lesssim_d L^{d-1}+
 \left\|\prod_{i=1}^d B_i(x,y)\right\|_{2\to2},
\end{equation}
where the norm on the right is that of the integral operator with the
displayed kernel. Indeed, expand the product, retaining the term with
all $B_i$. In each other term write every remaining $B_i$ as
$2A_i-2D_{\min(a,b)}$. Each of these terms has at least one coordinate with $D_a$
or $D_b$ alone. It is the kernel of $T_1 T_2^*$, with the absent cutoffs
replaced by $N+1$ on the appropriate side. If one side has all the original
cutoffs, the bound is $O_d(XL^{(d-1)/2})$. Otherwise it is $O_d(L^{d-1})$.
Absorbing the term linear in $X$ proves \eqref{red}.

\smhead{Dyadic intervals}
Set $J=\lceil\log_2(N+2)\rceil$ and write $\av_E$ for the
normalized integral on $E$. Intervals in a partition are half-open.
Write $z_I$ for the midpoint of $I$ and $cI$ for its concentric
dilate by $c>0$. Dyadic grids are nested.

\smhead{A monotone sum}
We use the same observation here and in Sections~\ref{graphsect}
and~\ref{multisize}. For a positive frequency measure $\mu_y$
depending on a spatial variable $y$, form
\begin{equation}\label{energy}
 \mathcal E_r=\sum_{I,W}|I|u_{I,W}^r,\qquad
 u_{I,W}=\av_{y\in I}\mu_y(W),\qquad r>1.
\end{equation}
Here the intervals $I$ partition space and for each $I$ the cells
$W$ partition frequency. This sum increases both when $I$ is
bisected, by convexity, and when two cells $W$ are merged, by
superadditivity. It is bounded by $\int\mu_y(\R)^r\,dy$.
The spatial increase controls the sum over children $I'$ of
$|I'|(u_{I',W}^{r/2}-u_{I,W}^{r/2})^2$ up to a constant, since
\[
 x^r-y^r-ry^{r-1}(x-y)\gtrsim_r(x^{r/2}-y^{r/2})^2
 \qquad(x,y\ge0)
\]
by homogeneity and Taylor expansion at $x=y$.

We first apply this observation to dispose of terms where the two
frequency indices are close compared to the reciprocal spatial scale.

\begin{lemma}\label{joinlemma}
For bounded integer labels $a,b$ on the circle and an integer $d_0$,
the kernel
\begin{equation}\label{join}
 \sum_{j=0}^{J-1}2^j(1+2^j|x-y|)^{-10}
 \1_{\{2^{j+d_0}\le |a(x)-b(y)|<2^{j+d_0+1}\}}
\end{equation}
defines a bounded operator on $L^2(\T)$ with an absolute bound
independent of $J,d_0,a,b$.
\end{lemma}
\begin{proof}
For nonnegative $L^2$ unit tests $u,v$, dominate the spatial kernels
by a geometrically weighted sum of normalized common-cell kernels
in translated dyadic grids at levels $\max(0,j-h-3)$, $h\ge0$.
Indeed three grids translated by $0,1/3,2/3$ suffice at every
length. More explicitly, on $|x-y|\le 2^{h-j}$ the two points
share a cell at the indicated level in at least one grid. Splitting
into these annuli costs a factor $O(2^{-9h})$ relative to the
normalized kernel of that cell. Use a nested dyadic frequency grid
with shift uniform modulo the largest width in the argument. In
the stated range of gaps the labels first join between widths
$2^{j+d_0}$ and $2^{j+d_0+2}$ with probability at least $1/2$.
Use \eqref{energy} with $r=2$ and
$\mu_y=u(y)\delta_{a(y)}+v(y)\delta_{b(y)}$. Its value is at most
four. Each frequency merger contributes twice the product of the
two child masses on $I$ divided by $|I|$, thus counting the pairs
first joined at that merger with precisely the spatial weight needed.
For fixed $h$ and either of the two possible merge levels relative
to $j+d_0$, these increments telescope in $j$ since the spatial
level is nondecreasing. Average over the shift and sum in $h$.
\end{proof}

\smhead{Separating the scales}
Let $\kappa$ be a real odd Schwartz function with
$c=\int_0^\infty\kappa(t)\,dt\ne0$. We will make two choices of $\kappa$.
With $\kappa_h(t)=h^{-1}\kappa(t/h)$,
\begin{equation}\label{resolution}
 \int_0^\infty \kappa_h(t)\,\frac{dh}{h}=c/t\qquad(t\ne0).
\end{equation}
For $0\le j<J$ use $h=\beta 2^{-j}$ with $1/2\le\beta\le1$
and integrate in $d\beta/\beta$. Up to an error with a positive
convolution majorant of bounded integral, $B_i$ is the resulting
sum of
\[
  (2\pi i c)^{-1}\kappa_h(t)\sgn(a-b)(e(at)-e(bt)).
\]
Indeed replace $(e(t)-1)^{-1}$ by $(2\pi i t)^{-1}$ on the
representative interval. The large lengths cost $O(1)$ there.
Below $2^{-J}$ use $|e(at)-e(bt)|\lesssim 2^J |t|$ and the first
absolute moment of $\kappa$. We may periodize after truncation,
since all nonprincipal copies together have bounded integral.
The other coordinates cost at most $O(J)$ each by their absolute
majorants.

\smhead{The comparison on a frequency interval}
Use an independently translated nested dyadic frequency grid in
each coordinate, with shift uniform modulo its largest width.
Let $w=2^j$ and let $W(a)$ be the cell of width $w$ containing $a$.
Write $l(W)$ for its lower endpoint. Before separating the two
exponentials replace the sign by
\[
       s_w(a,b)=\sgn(l(W(a))-l(W(b))).
\]
This changes only the case $W(a)=W(b)$, where $|a-b|<w$.
On this set retain the difference and use
\[
   |e(at)-e(bt)|\le 2\pi (|a-b|/w)(1+w|t|).
\]
By Schwartz decay and Lemma~\ref{joinlemma}, the resulting error summed
in $j$ has a positive majorant of bounded $L^2$ operator norm.
Indeed use \eqref{join} with $d_0=-l-1$. At $|a-b|/w\in[2^{-l-1},2^{-l})$ the cost is $O(2^{-l})$,
and equal labels contribute zero. Fixing the other arguments on
both sides, then integrating the remaining absolute kernels,
costs $O_d(J^{d-1})$ in all. This is why we first kept the exponentials together.
If $a-b=1$, for instance, the sign itself is changed with
probability $1-1/w$ in a uniformly translated grid.

Now expand the differences of exponentials. In each term of
the product at least $k$ exponentials are chosen at the same point.
Call this point $x$, interchanging the variables and conjugating
if needed, and retain $k$ such coordinates.
Fix the scales and both spatial arguments in the remaining $m$
coordinates. Absorb each of those exponentials into one of the
tests. Each remaining sign in these $m$ coordinates is a difference
of two strict order tests, with the ranks reversed for one of them.
We thus retain the comparison
\[
             q_j(y)<r_j(x)\qquad (1\le j\le m)
\]
on finite ordered sets. We call the positions in these sets ranks.
For example in a discarded coordinate the two ranks are the
indices of the frequency cells containing the two cutoffs, in
increasing or decreasing order. They are functions on the remaining
$k$ variables and can be arbitrary.
Integrating the $m$ spatial kernels in absolute value and summing
their scales costs $O_d(J^m)$ by Young's inequality on slice norms.
Thus we need an $O_d(J^{k-1})$ bilinear estimate in the retained
coordinates, since $m+k-1=2m$.

To be precise, the integral to be estimated is a sum over
$0\le j_i<J$ and an integral in $\prod_i d\beta_i/\beta_i$
of the forms
\begin{equation}\label{retained}
 \int_{\T^k\times\T^k} g(x) f(y)
       \prod_{l=1}^m\1_{\{q_l(y)<r_l(x)\}}
       \prod_{i=1}^k\left[
         e(a_i(x)(x_i-y_i))\kappa_{h_i}(x_i-y_i)
         s_{2^{j_i}}(a_i(x),b_i(y))\right]dx\,dy .
\end{equation}
Here $h_i=\beta_i2^{-j_i}$, the kernels are periodized and we use
$a_i,b_i$ for the two cutoffs on the fixed slices. The functions
$f,g$ include any phases from the discarded coordinates. One may
average \eqref{retained} over translations of the retained frequency
grids, which are independent of all the labels and tests.

\section{A first saving in three dimensions}\label{short}

We give a short argument which uses only the preceding section.
We approximate the comparison $q(y)<r(x)$ at one fixed precision.
This allows us to use a crude bound for the number of changes
of the approximation.

\begin{proposition}\label{firstgain}
On $\T^3$ we have $\|M_N\|_{2\to2}\lesssim (\log N)^{3/2-1/40}$.
\end{proposition}

Here take $\kappa$ smooth, real and odd, supported in $(-1/8,1/8)$,
with $c\ne0$ in \eqref{resolution}. We first prove a square
function estimate uniform in the integer-valued function $a$.
For
\[
 U_h g(y)=\int_\T g(x)e(a(x)(x-y))\kappa_h(x-y)\,dx
\]
we have
\begin{equation}\label{quickSquare}
 \int_{2^{-J}}^1\|U_hg\|_2^2\,\frac{dh}{h}\lesssim\|g\|_2^2.
\end{equation}
Indeed, write $t=x-x'$, $D=|a(x)-a(x')|$ and
$H(v)=\int_\R\kappa(z)\kappa(z-v)\,dz$. On squaring and integrating
in $y$ we obtain the kernel
\[
 e(a(x')t)h^{-1}H(t/h)\1_{\{hD\le1\}}
    +O\big(h^{-1}\1_{\{|t|\le h\}}\min(hD,(hD)^{-1})\big),
\]
with zero error if $D=0$. For $hD\le1$ replace
$e((a(x)-a(x'))(x-y))$ by one. Otherwise integrate by parts.
The error is summable by Lemma~\ref{joinlemma}, grouping according
to the dyadic size of $hD$. Since $H$ is even and has integral zero,
$F(v)=v^{-1}\int_0^v H(z)\,dz$ is bounded and compactly supported.
The integral of the main kernel without the phase is therefore
\[
  2^J F(2^Jt)-b^{-1}F(t/b),\qquad b=1/\max(1,D),
\]
when $b\ge2^{-J}$, and zero otherwise. The first term has a
majorant of bounded integral. For the second use
Lemma~\ref{joinlemma} at $2^j\le D<2^{j+1}$, treating $D=0$
and $D=2^J$ directly. This proves \eqref{quickSquare}.

\smhead{Choosing a cut}
On $Q=I\times K$ use normalized measure. Break ties in $r(x)$
by the first spatial coordinate, preserving all original comparisons
and making the distribution nonatomic. Let $0<\eta<1$. If an
interval $E$ of ranks has mass $\eta$, there is a cut in $E$ with
the following property in at least one direction. Choose a horizontal
line uniformly in $K$ and two points independently and uniformly
on its intersection with $Q$, or do the same with vertical lines.
The probability that their ranks are in $E$ on opposite sides
of the cut is $\gtrsim\eta^3$.

To see this, divide $E$ into $O(1/\eta)$ intervals of masses
$m_i\le c_1\eta^2$. The two conditional densities of interval $i$
on the lines through a random point of $Q$ are independent, each
with mean $m_i$. The probability that for some $i$ both exceed
$\eta/16$ is at most
$\sum_i(16m_i/\eta)^2\le256c_1\eta$.
Thus in one direction at least $\eta/3$ of the mass of $Q$ lies
in $E$ with conditional density of its own interval at most
$\eta/16$, taking $c_1$ small. Discard lines with conditional density
of $E$ less than $\eta/8$. A second point on the same line then
lies in a different interval of $E$ with probability at least
$\eta/16$. This gives $\gtrsim\eta^2$ in all. Some boundary has
the required property.

Consider any finite family of dyadic rectangles. Fix $I$ and descend
from each maximal $K_0$ with $I\times K_0$ in the family. At $K$
record a cut if it separates at least $c_2\eta^3$ of the horizontal
pairs still unassigned, taking $c_2$ sufficiently small. Use the
original probability on pairs, assign all such pairs to this cut
and repeat until no such cut exists. Pass the cuts and assignments
to descendants, restricting the line parameter to the new interval.
For each cut recorded at $K$ charge $|K|$. Since no pair is assigned
twice, integration over the line parameter gives
\begin{equation}\label{cutcost}
          \sum_{\text{cuts recorded at }K\subseteq K_0}|K|
                  \lesssim\eta^{-3}|K_0|.
\end{equation}
Do the same with the coordinates interchanged. At any $Q$ in
the family every interval of mass $\eta$ contains a recorded
or inherited cut from one of these constructions. Otherwise its
internal pairs are all unassigned in both directions, contradicting
the preceding observation. Taking one cut in each consecutive
interval of mass $\eta$, and adjoining the two extreme cuts,
gives $O(\eta^{-1})$ choices approximating any final interval
of ranks to within $2\eta$ in measure. The extreme cuts may be
recorded at the roots.

\begin{proof}[Proof of Proposition~\ref{firstgain}]
Use Section~\ref{kernel} with $k=2$. For $h_i=\beta_i 2^{-j_i}$,
$1/2\le\beta_i\le1$, put
\[
 U_{\mathbf h}g(y)=
   \int_{\T^2}g(x)e(a(x)\cdot(x-y))
                \prod_{i=1}^2\kappa_{h_i}(x_i-y_i)\,dx.
\]
Write $V_{\mathbf h}$ for the same operator with the three
restrictions $r(x)>q(y)$ and, after writing each sign as a difference of indicators,
a strict comparison between the cells of $a_i(x),b_i(y)$ for $i=1,2$, in either order.
Fix the discarded scale, grid and spatial arguments. The ranks,
cutoffs and input are now independent of both retained scales and
grids. Give the two spatial grids independent uniform translations
on $\T$, independent also of the frequency grids. Write $Q=I_1\times I_2$ with
$|I_i|=2^{-j_i}$ and $Q^\circ$ for the product of the middle
halves. At each pair of scales $y$ lies in such a $Q^\circ$ with
probability $1/4$. On $Q^\circ$ only $x\in Q$ contributes.

Group the $Q$ by
$\Lambda\le(\av_Q|g|^{5/3})^{3/5}<2\Lambda$, $\Lambda$ dyadic,
and let $\Omega_\Lambda$ be their union. The strong maximal
inequality and geometric summation give
$\sum_\Lambda\Lambda^2|\Omega_\Lambda|\lesssim\|g\|_2^2$.
Fix a group and put $G=g\1_{\Omega_\Lambda}\1_{\{|g|\le\Lambda\eta^{-1/2}\}}$.
We claim, with expectation over the frequency grids and integration
in $d\boldsymbol\beta=\prod_i d\beta_i/\beta_i$, that
\begin{equation}\label{quickClaim}
 \mathbb E\sum_{Q\text{ in group}}\int
 \|\1_{Q^\circ} V_{\mathbf h}g\|_2^2\,d\boldsymbol\beta
 \lesssim \Lambda^2|\Omega_\Lambda|
             (J^2\eta^{2/3}+J\eta^{-6}).
\end{equation}

On $Q^\circ$ replacing $g$ by $G$ costs $O(\Lambda\eta^{1/3})$
pointwise by the bound on its $5/3$ moment. Approximate the rank
test by the cuts above, constructed once for the group before choosing the frequency
translations or the dilations $\beta_i$. For each
frequency comparison the possible subsets of $Q$ form a chain.
Choose $O(\eta^{-1})$ members approximating all the others to
within $\eta$ in relative measure, by grouping their measures
into intervals of length $\eta$. Each member is a union of whole
frequency cells pulled back by $a_i$. These replacements cost
$O(\Lambda\eta^{2/5})$ by H\"older. Their squared errors and the
truncation give the first term of \eqref{quickClaim} since the
rectangles of a given shape are disjoint.

For a rank cut $t$ write $G_t=G\1_{\{r>t\}}$. For any one of
the $O(\eta^{-2})$ intersections $E$ of frequency tests we have
\begin{equation}\label{quickCross}
 \|\1_{Q^\circ}U_{\mathbf h}(G_t\1_E)\|_2^2
 \le\|\1_{Q^\circ}U_{\mathbf h}G_t\|_2^2+\mathcal E_Q,
\end{equation}
where, writing $D_i=|a_i(x)-a_i(x')|$ and $W_i$ for the cell map,
\[
 \mathcal E_Q=\frac{C}{|Q|}\int_{Q\times Q}|G(x)G(x')|
 \sum_{i=1}^2
 \frac{\1_{\{W_i(a_i(x))\ne W_i(a_i(x'))\}}}{1+|I_i|D_i}\,dx\,dx'.
\]
Indeed split the unrestricted square according to $E$ and its
complement. In the cross term some pair of cells differs. Integrate
by parts once in that output coordinate on the middle half, where
the boundary terms satisfy the same bound. The expected fraction
is at most $\min(|I_i|D_i,(|I_i|D_i)^{-1})$, taken as zero at $D_i=0$.
Hence
\[
           \mathbb E\sum_Q\mathcal E_Q\lesssim J\|G\|_2^2.
\]
For each $i$ fix the two transverse input coordinates and the
transverse scale, and sum in $j_i$ by Lemma~\ref{joinlemma}.
The transverse average has norm at most one and there are $J$
transverse scales. Since the choices can depend on $y$, bound
their maximum squared by the sum of their squares. Even summing
\eqref{quickCross} over all $O(\eta^{-3})$ choices on each $Q$
costs at most $CJ\eta^{-4}\Lambda^2|\Omega_\Lambda|$ for this error.

Finally consider a cut $t$ recorded on $I\times T$ with $I$
fixed. On the middle halves of all its descendants $I\times K$
we may replace $G_t$ in the unrestricted term of \eqref{quickCross}
by the single function $G_t\1_{I\times T}$. Thus its total
squared cost, before counting the frequency choices, is at most
\[
 C\|G_t\1_{I\times T}\|_2^2\le C\Lambda^2\eta^{-1}|I||T|.
\]
Indeed at each vertical scale the output intervals are disjoint.
For fixed $x_1,y_1$ apply \eqref{quickSquare} to
\[
 x_2\longmapsto G_t(x)\1_{I\times T}(x)e(a_1(x)(x_1-y_1)).
\]
Cauchy--Schwarz in the horizontal average gives the stated bound
since $|\kappa_{h_1}(x_1-y_1)|$ has bounded integral in either
variable. Sum by \eqref{cutcost}, with the area of the
rectangle of each record as weight. The maximal rectangles for
a fixed transverse length are disjoint. Including both directions
and the frequency choices gives
$C\Lambda^2\eta^{-1}\eta^{-3}J\eta^{-2}|\Omega_\Lambda|$,
proving \eqref{quickClaim}.

Take $\eta=J^{-3/20}$, so both terms cost $J^{19/10}$. Sum over $\Lambda$ and average over the
spatial grids. Cauchy--Schwarz over the $J^2$ scale pairs bounds
the two-dimensional form by $CJ^{1+19/20}\|g\|_2\|f\|_2$.
The third coordinate costs $J$. Thus \eqref{red} gives
$X^2\lesssim J^{59/20}$, as claimed.
\end{proof}

\section{Packets and comparisons}\label{packets}

We return to \eqref{retained} in dimension $k=m+1$. The first saving
used a single approximation to a rank interval. To obtain the sharp
bound we will decompose each interval at all precisions and use
cancellation on both sides of the form. We first choose the kernel
so that one factor has compact spatial support and the other has
compact Fourier support.

Take a real even smooth $\phi$ supported in $(-1/4,1/4)$ with mean
zero. Choose a real odd Schwartz function $\psi$ with Fourier support
in intervals of radius $1/10$ about $\pm300$, such that
$\kappa=\phi*\psi$ satisfies $c=\int_0^\infty\kappa(t)\,dt\ne0$.
For example use the derivative of an even function with nonnegative
Fourier transform supported on the two intervals, taking $\wh\phi$
of one strict sign on their support. This is possible by
differentiating a sufficiently narrow smooth even bump twice.
Separate the two components of $\psi$ according to the sign
of the frequency and expand the product in \eqref{retained}.

\smhead{Displacing the comparison}
Write the convolution in each retained variable as an integral
in $z$ of $\phi_h(x-z)\psi_h(z-y)$, with the same convention
for dilations as for $\kappa$. Split $e(a(x-y))$ at $z$.
Reflect each retained coordinate and both its labels as necessary,
changing an overall sign, so that in the integral with center $z$
the ordinary packet has the form
$\psi^\circ((y-z)/h)e(a(z-y))$ with $\wh{\psi^\circ}$ supported
near $+300$. Here $\psi^\circ$ denotes the reflected component from
$\psi_h(z-y)$. The conjugate of this packet has frequencies below $a$.
The large gap between its frequency support and $a$ leaves room
to move the comparison away from the cell boundary.
Reflect the corresponding frequency grid as well, ignoring the
null choice of shifts putting an integer on a boundary.
With $W=W(a)$ replace $s_w(a,b)$ by
\begin{equation}\label{sign}
                 2\1_{\{b<l(W)-20w\}}-1+\1_{\{b\in W\}}
\end{equation}
where $l(W)$ is the lower endpoint.
Both expressions vanish on the same cell. They can differ only
on distinct cells with $|a-b|\le22w$. A uniform shift separates
$a,b$ with probability $\min(1,|a-b|/w)$. Hence the expected
absolute error is
$\lesssim\min(1,|a-b|/w)\1_{\{|a-b|\le 22w\}}$.
By \eqref{join} its sum against the absolute single-scale kernels
has bounded operator norm. Indeed group by the dyadic size
of $|a-b|/w$ and sum the resulting geometric series. This
one-dimensional estimate is applied after fixing the other spatial
arguments on both sides. The averaging is legitimate because the
initial cell comparison had uniformly bounded error, and we take
absolute values of all other factors for this error. Keeping the
other retained coordinates
in absolute value costs $O_d(J^{k-1})$, as required. From now on fix
the grids and use one of the three tests in \eqref{sign} in each
coordinate. Denote these functions by $\sigma_W(b)$.

\smhead{Averaging the centers}
Write $Q=\prod_{i=1}^k I_i$ for a spatial rectangle and
$P=\prod_{i=1}^k W_i$ for a frequency rectangle. Each spatial
length is $2^{-j_i}$ and the frequency length is its reciprocal.
Let $z$ be the center of $Q$. In each coordinate translate the
whole spatial grid by a uniform shift on $\T$, independent across
coordinates and shared across levels. We can restrict
to intervals $I$ with the following property. For every $b\ge8$,
the dyadic ancestor $I[b]$ of length $\min(1,2^b|I|)$ contains
the concentric interval of length $2^{b/2}|I|$ projected onto
$\T$. At each level the fraction of excluded centers is bounded by
\[
   \sum_{b\ge8}(2^{-b/2}+2^{1-b})<1/2
\]
by counting positions in the ancestor. At length one the condition
is automatic.

Indeed the convolution $\phi_h*\psi_h$ integrates over the center.
For each level the mean of $\sum_I |I|F(z_I)$ over just the retained
intervals is exactly their fraction times $\int_\T F$. Each
center is uniform and retention depends only on its position in
the untranslated grid. Divide by this fraction, a bounded factor
per coordinate which we may drop in estimates of the sum of
absolute pairings. After periodization lift the compact factor
with $x\in I$ and integrate $y$ on the line with periodic data.
Integer modulations make the lifts consistent. Keep the dilations
$\beta$ fixed, one per axis.

For clarity put $t=(y-z_I)/|I|$, $w=1/|I|$ and
$\theta=(a-l(W))/w$. The ordinary factor after the normalization
by $|I|^{-1}$ is
\[
 e(-l(W)(y-z_I))\,
       \beta^{-1}\psi^\circ(t/\beta)e(-\theta t).
\]
Extend the last two factors smoothly in $\theta$ by cutting off
on $(-1/5,6/5)$, without changing $[0,1]$, and expand in a Fourier
series of period four. This gives terms
\[
  e(n\theta/4)e(-l(W)(y-z_I))u_n(t)\qquad(n\in\Z).
\]
Every fixed Schwartz seminorm of $u_n$ decreases faster than any
power of $1+|n|$, by integration by parts. Also $\wh u_n$ is supported
within distance two of $A=300/\beta$, since before integrating in
$\theta$ the support is within $1/(10\beta)$ of $A-\theta$.
Thus, up to rapidly summable factors, the conjugate of the spatial
packet is precisely a packet of Lemma~\ref{direct} with
central frequency $l(W)-Aw$. We have used no spatial truncation on
this side.

Use the notation
\[
 U_{I,W}(y)=e(-l(W)(y-z_I))u((y-z_I)/|I|),\quad
 \phi_I(x)=\beta^{-1}\phi((x-z_I)/(\beta|I|)).
\]
The functions $u$ now have uniformly bounded prescribed seminorms.
For fixed Fourier indices $n=(n_1,\ldots,n_k)$ the remaining form is the
sum over $Q,P$ of $|Q|$ times the ordered pairing of two measures
on ranks. For tests $g,f$ on the $k$-dimensional torus these are
\begin{align}
 A_{QP}(E)
 &=\av_{x\in Q} g(x)\1_{\{a(x)\in P,\ r(x)\in E\}}
          e(a(x)\cdot(x-z))
          \prod_{i=1}^k \phi_{I_i}(x_i)e(n_i\theta_i(x)/4),\label{A}\\
 B_{QP}(E)
 &=\frac1{|Q|}\int_{\mathbb R^k} f(y)\1_{\{q(y)\in E\}}
      \prod_{i=1}^k U_{I_i,W_i}(y_i)\sigma_{W_i}(b_i(y))\,dy .\label{B}
\end{align}
The ordered pairing is $\int B_{QP}(\prod_{j=1}^m(-\infty,t_j))\,dA_{QP}(t)$.
Here $a,b$ and $\theta_i$ have their reflected meanings.
All spatial averages involving $g$ are on the translated unit
cube with its dyadic descendants, and $f,b,q$ are extended
periodically. These formulas follow by splitting each phase at $z$.
It will suffice to allow a polynomial loss in $1+|n|$.

\section{An ordered pairing of measures}\label{pair}

We will estimate the two measures \eqref{A} and \eqref{B}
separately. The first is supported on the graph of the chosen
frequencies in the sense that for each $x$ only the cell $P$
containing $a(x)$ occurs. The second has no such restriction.
For this reason we use different variation exponents for the two
measures.

Fix the grids and take $f,g$ of norm one. Write $s=19/10$ and
$u_0=9/5$, so $u_0'=9/4$. For any dyadic rectangle $Q$ write
\[
 \md_Q F=\sum_{h_1,\ldots,h_k\ge0}2^{-10\sum_i h_i}
                     \av_{\prod_i I_i[h_i]} F.
\]
For nonnegative periodic $F$ and
$\chi_Q(y)=\prod_i(1+|y_i-z_{I_i}|/|I_i|)^{-1}$ we have on the retained rectangles
\begin{equation}\label{tail}
 \frac1{|Q|}\int_{\mathbb R^k}\chi_Q(y)^{30}
             F(y)\,dy \lesssim_d \md_Q F.
\end{equation}
In one variable use concentric intervals of length $2^l|I|$,
$l\ge0$. The $l$th cost is at most $C2^{-30l}2^{2l+8}$
times the average on $I[2l+8]$, by retention until length one,
and then by periodicity. This is $O(2^{-10(2l+8)})$ times that
average. Iterate in the coordinates.

Group the rectangles by
$\Lambda\le(\md_Q(|g|^s+|f|^s))^{1/s}<2\Lambda$
for dyadic $\Lambda>0$ and denote their union by $\Om_\Lambda$.
The strong maximal function dominates these averages up to a constant
at every point of $Q$. By its $L^{2/s}$ bound and geometric summation,
\begin{equation}\label{norm}
 \sum_\Lambda\Lambda^2 |\Om_\Lambda|\lesssim1.
\end{equation}

Work in a single group. In \eqref{A} and \eqref{B} replace the tests
by $g_0=g/\Lambda$ and $f_0=f/\Lambda$, keeping the notation
$A_{QP},B_{QP}$. Set
\[
 p_{QP}=\av_Q |g_0|\1_{\{a\in P\}}.
\]
In particular $p_{QP}\le 2$. For a measure $A$ on ranks write
$V^r A$ for the supremum of
$(\sum_i|A(E_i)|^r)^{1/r}$ over pairwise disjoint axis-parallel boxes of ranks.
Use the original finite ranks here. Put
\[
 \delta=9/10,\qquad
 \WW(p,b)=\min(p|b|,p^\delta |b|^2).
\]
We omit pairs with $p_{QP}=0$. We record the estimates needed
for the two measures.

\begin{proposition}\label{pairprop}
With $q_0=50$ and $r_0=200/197$ we have
\begin{align}
 \sum_{Q,P}|Q|p_{QP}^{-\delta} (V^{r_0} A_{QP})^2
 &\lesssim (1+|n|)^2 J^{k-1}
  |\Om_\Lambda|,
                                                      \label{gside}\\
 \sum_{Q,P}|Q|\WW(p_{QP}, V^{q_0} B_{QP})
 &\lesssim J^{k-1}|\Om_\Lambda|.                            \label{fside}
\end{align}

\end{proposition}

We prove \eqref{gside} in Section~\ref{graphsect} and
\eqref{fside} in Section~\ref{other}, subject to the
one-dimensional estimate proved in Sections~\ref{trees}--\ref{sumsect}.
We first explain how they imply \eqref{sharp}.

\begin{proof}[Deduction of the upper bound from Proposition~\ref{pairprop}]
Write $A=V^{r_0}A_{QP}$, $B=V^{q_0}B_{QP}$, $p=p_{QP}$.
Since $1/r_0+1/q_0>1$, the ordered pairing is bounded by $C_m A B$.
The following argument is a finite product version of Young's
inequality for Stieltjes integrals \cite{Y}.
For an interval $U$ of ranks in coordinate $j$, define its weight
as the supremum of $\sum_l |B_{QP}(E_l)|^{q_0}$ over disjoint boxes
inside the slab $t_j\in U$. This is superadditive on disjoint
intervals and the full weight is $B^{q_0}$. Recursively split
each interval of positive weight at the first pivot where the
prefix including the pivot reaches half its weight. The two
intervals strictly before and after it have at most half the
weight. Recurse on these, discarding zero weights and singletons.
Each strict comparison first separated at this split has one of
three forms, from the first interval to the pivot, from the first
interval to the last, or from the pivot to the last. Zero weight
slabs contribute nothing.

For fixed depths $l_1,\ldots,l_m$ of the splitting nodes and
one of these three choices per coordinate, the resulting pairs
of boxes are disjoint on each side. The $B_{QP}$ values have
$\ell^{q_0}$ norm at most $B$ and supremum at most
$2^{-\max l_j/q_0} B$. The $A_{QP}$ values have $\ell^{r_0}$
norm at most $A$. H\"older thus bounds this sum by
\[
    AB\,2^{-(\max l_j)(1/q_0-1/r_0')},
          \qquad 1/r_0'=1-1/r_0 .
\]
Sum over the depth vectors and choices. This proves the bound.
The total absolute mass
on the graph also bounds the pairing by $C p B$. Together,
\[
  |\text{pairing}|\lesssim p^{-\delta} A^2+\WW(p,B).
\]
Consequently \eqref{gside} and \eqref{fside}, after multiplication
by $\Lambda^2$ and summation using \eqref{norm}, prove the desired
$k$-dimensional bound. Rapid decay in $n$ absorbs the polynomial
factor. The remaining $m$ coordinates cost $J^m$ in the squared
estimate, giving $X^2\lesssim_d J^{2m}$ by \eqref{red}. Measurable
selection gives the maximal inequality.
\end{proof}

\section{Partitions of the ranks}\label{ranks}

For a single rectangle $Q$ one could partition each rank
coordinate according to its distribution on $Q$. To sum in
one spatial direction, however, we need
to use the same rank intervals for many different rectangles.
We allow the partition to depend on the direction. The first
assertion of the following lemma allows us to choose a direction
for each piece of a rank box. The second bounds the cost of
changing the partition in that direction.

Let $k=m+1$, $m\ge1$. Use the dyadic ancestors in $\md_Q$, capped
at the whole circle. Let $H\ge0$ be in $L^v(\T^k)$, $v>1$, and let
$\nu_z$ be measurable probability measures on $[0,1]^m$ such that
$\int H(z)\nu_z\,dz$ has nonatomic marginals. Write
\[
 d_Q(B)=\md_Q(H(z)\nu_z(B)),\qquad d_{Q,j}(E)=d_Q\{u:u_j\in E\}.
\]
Use half-open intervals with the final endpoint included at $1$.
Call the members of any fixed finite family of spatial rectangles
admissible, assuming $\md_Q H^v\le1$ and $d_Q([0,1]^m)\le1$ on this
family.

\begin{lemma}\label{ranklemma}
For every $\kappa_0>0$, each admissible $Q$ has lists
$\mathcal C^i_{Q,D}$ of rank boxes $C$ with $D/2<d_Q(C)\le D$,
indexed by $1\le i\le k$ and dyadic $0<D\le1$. Every rank box
is a disjoint union, up to a $d_Q$-null set, of boxes on the lists,
using $O(D^{-\kappa_0})$ pieces at each $D$ across all directions.

Fix $i,D$ and all transverse intervals $I$, writing $Q=I\times K$
after permuting coordinates. The admissible $K$ split into collections,
each having a largest member $P_0$. The top lengths sum to
$O(|\bigcup K|)$. Within each collection, for every dyadic interval $S$,
\begin{equation}\label{list}
 \sum_C\left|\bigcup_{K\subseteq S:\ C\in\mathcal C^i_{I\times K,D}} K\right|
       \lesssim D^{-1-\kappa_0}|S|.
\end{equation}
The union in \eqref{list} uses only members of the given collection.
Constants can depend on $k,v,\kappa_0$.
\end{lemma}

\begin{proof}
We construct partitions of each rank coordinate in each spatial
direction. A sufficiently heavy interval will have an interior cut
in all but at most one direction. We also need to control how often
the cells change as we pass to smaller spatial intervals.

\smhead{One spatial average}
First consider a rectangle $A$, a weight $W\ge0$ proportional to $H$
with $\av_A W^v\le1$, and one marginal $\sigma_z$ of $\nu_z$. Put
$b(E)=\av_A W(z)\sigma_z(E)$ and fix $0<s<1/10$. In direction $i$
use the measures
\[
 \mu_y=\av_{z_{\widehat i}\in A_{\widehat i}}W(z)\sigma_z,
 \qquad z_i=y,\qquad h(y)=\mu_y([0,1]).
\]
They depend only on the transverse intervals for fixed $W,\sigma$.
Represent $\mu_y$ by its nondecreasing quantile map on $[0,h(y))$.
Divide this domain into consecutive blocks of length $\alpha=s/128$,
discarding the last incomplete block. Record for each block the closed
interval between its essential extreme ranks, with mass $\alpha$.
Average in $y$ on $A_i$. The mass of recorded intervals meeting a
given interval $E$ is at most $b(E)+2\alpha$. By monotonicity only
the two end blocks can contribute extra mass, including a possible
jump over $E$. Fixed endpoints have zero $\mu_y$-mass almost everywhere.

Suppose $b(E)\ge s$. Divide $E$ into at most $1+1/\eta$ consecutive
bins of $b$-mass at most $\eta=c_v\alpha^2s^{v/(v-1)}$, using
nonatomicity.
In each pair of directions the events that a given bin of mass $w$
has conditional mass at least $\alpha$ depend on distinct coordinates.
Under normalized Lebesgue measure on $A$ they are independent, each
of probability at most $w/\alpha$. Since $\sum w^2\le\eta b(E)\le\eta$,
the set where some bin is bad in both directions has relative
volume at most $\eta/\alpha^2$,
and normalized $W$-mass at most $s/16$ by H\"older for small $c_v$.
Projecting $W(z)\sigma_z(du)\,dz/|A|$ onto the rank and either
spatial coordinate shows that in one of the two directions at least
$15s/32$ of the quantile mass lies in $E$ in bins of conditional
mass less than $\alpha$. Discarding incomplete and end blocks costs
at most $3\alpha$. A remaining block meeting such a bin in positive
mass must meet another bin in positive mass. Its recorded interval
lies in $\overline E$ and crosses an internal bin boundary in its
interior. Consequently the mass of these crossing intervals is at
least $s/4$ in at least one member of every pair, hence in at least
$k-1$ directions.

\smhead{Keeping cuts along a tree}
For fixed transverse intervals start at a spatial root $A_*$ in
direction $i$ with $\av_{A_*}h\le1$. Traverse its dyadic tree to
any finite depth. Visit nodes $A_i$ where $\av_A W^v\le1$.
Start with all blocks unassigned. At a visit, while some point is
interior to unassigned recorded intervals of averaged mass
$>2\epsilon$, assign at least $\epsilon$ of this mass to a common
nondegenerate closed subinterval of those intervals, where
$\epsilon=c s\eta$ with $c$ small. Indeed, shrink a closed
neighborhood of the point until the blocks whose recorded intervals
contain that neighborhood have sufficient unassigned mass, then
assign all those unassigned blocks to that neighborhood.
Each block at each $y$ is assigned at most once,
and each visit makes finitely many assignments.

For assignment $l$ let $\lambda_l$ be uniform probability on the
chosen subinterval and $f_l(y)$ the assigned mass at $y$, extended
by zero outside the assigning node. Then $\sum_l f_l\le h$.
At each node use the measure
$\pi=\sum_l a_l\lambda_l$, where $a_l=\av_{A_i}f_l$ for assignments
made there or at ancestors. At visits $\pi(E)\le b(E)+2\alpha$.
In any direction with the crossing property, the crossing mass
still unassigned is at most $2\epsilon(1+1/\eta)\le s/8$.
All assigned crossing mass contributes to $\pi(E)$ by nonatomicity,
so $\pi(E)\ge s/8$. This argument uses only the assignments through
the current node, so the starting trees may differ between directions.

Inherit the partition from the parent, initially one cell. At visits
bisect cells of $\pi$-mass greater than $4\alpha$ into equal masses
until none remain, then merge adjacent pairs of combined mass below
$\alpha$ until none remain. Each cell now has mass at most
$4\alpha<s/8$, so $E$ has an interior cut in each successful
direction. In every direction any interval $U$ contains
$O(1+b(U)/s)$ whole cells by the adjacent pair bound.

The integral over $A_*$ of the number of operations on a path is
$O(s^{-1}\log(2/s)|A_*|)$. Indeed with $p_C=\pi(C)$ on the current
partition take the potential
\[
 F=\sum_l a_l\log a_l-\sum_C p_C\log p_C,\qquad 0\log0=0.
\]
Spatial subdivision before new assignments increases $F$ on average.
This is convexity in the $a_l$ by the log-sum inequality, since
$p_C=\sum_l\lambda_l(C)a_l$ and each column sums to one.
Adding assignments of total mass $b_*$ costs at most
$b_*(1+\log(1/\epsilon))$, since every new $a_l\ge\epsilon$
and $(x\log x)'\le1$ up to mass one. These masses summed with
spatial weights are at most $\int_{A_*}h$. Each bisection gains
at least $4\alpha\log2$, each merger costs at most $\alpha\log2$,
and mergers never outnumber bisections along a path. Finally
$F\le(\sum_l a_l)\log(\#\text{cells})$ by normalizing both vectors
to mass one. There are $O(1/s)$ cells even at unvisited nodes by
inheritance. The terminal mass integrated along paths is at most
$\int_{A_*}h\le |A_*|$. Telescoping from zero gives the claimed bound
since $\log(1/\epsilon)\lesssim_v\log(2/s)$.

\smhead{Combining the ancestors}
Write $Q[\mathbf h]$ for the product of the $h_i$-th ancestors,
$\mathbf h\in\Z_{\ge0}^k$.
Fix a large integer $A_0$ depending only on $k,\kappa_0$ and use
one dyadic marginal scale $0<\Delta\le1$. Set
\[
 t=\Delta/(4A_0),\quad n=|\mathbf h|_1,\quad
 \lambda=10(1-1/v),\quad W_n=2^{-10n/v}H,\quad
 s_n=c_k t\,2^{\lambda n}(1+n)^{-k-2}.
\]
On $A=Q[\mathbf h]$ we have $\av_A W_n^v\le1$ by admissibility.
For the $j$th marginal write $b_{\mathbf h}$ for the preceding
average with $W_n$. Then $d_{Q,j}=\sum_{\mathbf h}2^{-\lambda n}
b_{\mathbf h}$. Retain offsets with $s_n<1/10$ and take the common
refinement of their partitions at precision $s_n$, separately for
each $i,j,\Delta$. If $d_{Q,j}(E)\ge t$ some retained offset has
$b_{\mathbf h}(E)\ge s_n$, since omitted ones have
$b_{\mathbf h}(E)\le1\le10s_n$ and we choose $c_k$ so that
$\sum_{\mathbf h}10\,2^{-\lambda n}s_n<t$. Thus $E$ contains a cut
in at least $k-1$ refined partitions. Put $L_\Delta=1+\log(1/\Delta)$.
An interval of marginal mass $\le\Delta$ contains $O(L_\Delta^{2k+2})$
whole cells of any refinement. Indeed $n=O(L_\Delta)$ and each
offset contributes at most $O(1+2^{\lambda n}\Delta/s_n)$ interior
cuts by the whole-cell bound.

Fix $i,I$ and a maximal admissible $K_0$. Along each path below it
count all initial cells and every cell newly present relative to
the preceding admissible node. If a cell disappears and later
returns, this begins a new occurrence of the cell. For one
$j,\Delta$ the integral of this count over $K_0$ is
\begin{equation}\label{rankbirths}
             O(\Delta^{-1}L_\Delta |K_0|).
\end{equation}
Indeed at fixed offset the transverse ancestors are fixed. For
ancestors of $K$ strictly larger than $K_0$ use separate one-node
trees, at most $h_i$ distinct nodes, reusing identical partitions.
For the rest use the full tree down to the required depth rooted
at $K_0$ with these transverse ancestors. Its $W_n^v$ average is
at most one by admissibility at $I\times K_0$ with offset $h_i$
replaced by zero. On this auxiliary tree visits depend only on
the $W_n^v$ average, even at intervening levels. The sampled
ancestors descend along the same path, so between successive
distinct visits we charge disjoint segments of this tree. Each
cut insertion or deletion creates at most two cells in the common
refinement. Counting also the initial and larger partitions, the
integrated cost per offset is
$O((1+h_i)s_n^{-1}\log(2/s_n)|K_0|)$. Summing proves
\eqref{rankbirths} by geometric decay.

\smhead{Decomposing a box}
For a box $B=\prod_j E_j$ of positive joint mass put
$u_j=d_{Q,j}(E_j)$, choose dyadic $D_j/2<u_j\le D_j$, and let
$V(B)=\prod_j u_j$. Divide each edge into $A_0$ consecutive pieces
of equal marginal mass $u_j/A_0>D_j/(4A_0)$. Each has a cut at scale $\Delta=D_j$ in
at least $k-1$ directions. Record one such cut for each of $k-1$
directions and call the omitted direction the type. Group pieces
from the first through the last of its type, including intervening
pieces of any type. Repeat on the remainder. There are at most
$k$ groups per edge since no starting type repeats.

Take products of groups. If one group is a singleton, keep the
product for recursion. Otherwise the first and last pieces match
in type on each edge. Choose a direction $i$ omitted by none of
these $m<k$ types. Between the two recorded cuts in this direction
on each edge lies a union of whole cells. Output their products
of positive joint mass. The remainder splits into at most $2m$
disjoint boxes for recursion by specifying the first coordinate
outside its inner interval and the side on which it lies.

Each child reduces one marginal by a factor at least $A_0$, since on
one edge it stays in the first or last piece of a group.
Fix $0<a<\min(1,\kappa_0)/m$ and take $A_0$ large enough that
$(1+2m)k^m A_0^{-a}\le1/2$. Thus the sum of $V^a$ over all processed
boxes is at most two and the remaining mass tends to zero since
$d_Q(B)\le V(B)^{1/m}\le V(B)^a$. An output of mass $>D/2$
requires every parent marginal $u_j>D/2$. There are at most
$2(2/D)^{ma}$ such parents, each producing $O(L_D^{m(2k+2)})$
outputs. This gives the desired count.

\smhead{Counting products of intervals}
On list $i,D$ include all products of cells in direction $i$ at
scales $D_j\ge D$, with marginal masses at most $D_j$ and joint
mass in $(D/2,D]$. These include every output just described.
Write $d_K=d_{I\times K}$. For each fixed $C$ and dyadic $T$,
\begin{equation}\label{maxdesc}
 \left|\bigcup_{K\subseteq T:\ d_K(C)>D/2} K\right|
             \lesssim D^{-1} d_T(C)|T|.
\end{equation}
Indeed $d_K(C)$ is a sum of averages of a fixed nonnegative function
over ancestors of $K$ with weights $2^{-10b}$ at height $b$, after
the transverse averages. Terms up to $T$ are dominated on $K$ by
a constant times the dyadic maximal function of this function restricted to $T$,
and higher terms sum to at most $d_T(C)$. Apply the weak maximal
inequality.

Charge each cell creation in \eqref{rankbirths} its scale $\Delta$,
summed over $j$ and $\Delta\ge D$. The integrated charge is
$O(L_D^2|K_0|)$. Begin a collection at $K_0$, restarting at any
admissible node whose charge would bring the running path total
above $L_D^2$. Start each top at zero, omitting its own charge.
The segments from each top excluded to the next included are
disjoint along a path and each costs more than $L_D^2$. Thus
the total top length is $O(|K_0|)$.

Within a collection start at a member $S$ and fix a tuple $(D_j)$.
All initial products there have total $d_S$-mass at most one,
costing $O(|S|/D)$ in \eqref{list} by \eqref{maxdesc}. For each
later creation of a cell $U$ in coordinate $j$, take the first
nodes $T$ on each path where its marginal mass is at most $D_j$,
possibly at creation, ending this occurrence if $U$ disappears.
These nodes are disjoint. At each $T$ pair $U$ with all products
of the other current cells. The resulting boxes have total
$d_T$-mass at most $D_j$, costing $O(D_j|T|/D)$ for all subsequent
uses by \eqref{maxdesc}. To see coverage, consider the latest
creation among the current factors of a product at its use. If all
were present throughout from $S$, this is an initial product.
Otherwise, taking the latest factor as $U$, all the others were
present continuously from its creation through the use, hence at
that first $T$.

For a creation at $K$ the disjoint first nodes have total length
at most $|K|$. Thus the cost per creation for this tuple is at most
a constant times its charge multiplied by $|K|/D$. Integrating
the path budget on $S$ and allowing $O(L_D^m)$ tuples
costs $O(D^{-1}L_D^{m+2}|S|)$, proving \eqref{list}. For arbitrary
$S$ sum over maximal members of the collection contained in $S$.
Finally the maximal admissible $K_0$ are disjoint, yielding the
stated total top length.
\end{proof}

\section{The estimate on the graph of the cutoffs}\label{graphsect}

Our purpose here is to prove \eqref{gside}. The point of the
exponent $t>1$ in the estimate below is that its gain $D^t$
will pay for a list of length slightly larger than $D^{-1}$.

\smhead{The common measure}
In each rank coordinate spread each rank uniformly over its own
subinterval of $[0,1]$ in the given order and take products.
Write $\nu^g_x,\nu^f_y$ for the resulting distributions
of the ranks $r(x),q(y)$ respectively. Extend \eqref{A} and
\eqref{B} to boxes on this cube by using the masses of the
box under these distributions in place of the indicators.
This preserves all original boxes at the original cuts. We use
this extension only to bound variation. The ordered pairing is
always evaluated on the original finite ranks.
For Lemma~\ref{ranklemma} take
\[
 H=c_0(|g_0|+|f_0|^{u_0}),\quad v=s/u_0,\qquad
 H(z)\nu_z=c_0\big(|g_0(z)|\nu^g_z+|f_0(z)|^{u_0}\nu^f_z\big).
\]
At zeros of $H$ take $\nu_z$ arbitrary.
Choose $c_0>0$ small so that $\md_Q H^v,d_Q([0,1]^m)\le1$
throughout the group. Take this group as the admissible rectangles
and apply the lemma with $\kappa_0=1/1000$. Both measures in
\eqref{A} and \eqref{B} are absolutely continuous with respect
to $d_Q$ since the enlarged rectangles include the entire torus.

Take any one of the lists and permute the axes so its direction
is $k$. Write $Q=I\times K$ with $K$ the last interval.
Use the notation $x=(x',x_k)$, $a=(a',a_k)$ and
$P=P'\times W_k$. For fixed $I$ and $C$ on this list, put
\[
 u_{QP}(C)=\av_Q |g_0|\1_{\{a\in P\}}\nu^g_x(C).
\]
Here $Q=I\times K$ and $C$ is fixed at precision $D$.
In $A_{QP}(C)$ use $\nu^g_x(C)$ in place of the rank
indicator. Put $t=103/100$. We claim
\begin{equation}\label{graphline}
 \sum_{K:\ C\in\mathcal C^k_{I\times K,D}}
     |K|\sum_P u_{QP}(C)^{t-2}|A_{QP}(C)|^2
 \lesssim (1+|n|)^2 D^t
       \left|\bigcup_{K:\ C\in\mathcal C^k_{I\times K,D}} K\right|.
\end{equation}
Zero masses are omitted. As in \eqref{list}, the sum here is within one collection.
A single direction of cancellation suffices since $C$ is unchanged
as $K$ varies.

\smhead{A one-dimensional inequality}
To prove \eqref{graphline} we first give an estimate on the line.
The modulation of the Haar coefficient can change from one
interval to the next.

\begin{lemma}\label{haarline}
Let $\mu_{\gamma,y}$ be positive frequency measures and let
$\sigma_{\gamma,y}$ be complex measures with $|\sigma_{\gamma,y}|\le
\mu_{\gamma,y}$. Assume measurability in $y$ and locally integrable
total masses. There are finitely many
indices $\gamma$. For dyadic spatial intervals $S$ of a given
length use all cells $W$ of width $w$ in one dyadic frequency grid,
doubling $w$ when $S$ is halved. Choose real numbers $c_S$ with
$|c_{S'}-c_S|\le L/w$ for every child $S'$ of $S$.
Write $\epsilon_S$ for the Haar sign, equal to $1$ on the first
half of $S$ and $-1$ on the second. For each $\gamma,S,W$ put
\[
 u=\av_{y\in S}\mu_{\gamma,y}(W),\qquad
 v_S=\av_{y\in S}\epsilon_S(y)\int_W e(a(y-c_S))\,d\sigma_{\gamma,y}(a).
\]
Let $E_S=\av_{y\in S}\sum_\gamma\mu_{\gamma,y}(\R)$. For $1<t\le2$
and any finite selection of intervals with $E_S\le H$,
\begin{equation}\label{linepower}
 \sum_S |S|\sum_{\gamma,W}u^{t-2}|v_S|^2
      \lesssim_t (1+L)H^t\left|\bigcup S\right|.
\end{equation}
Terms with $u=0$ are omitted.
\end{lemma}

\begin{proof}
Start at maximal selected intervals. Within each such top $T$
stop at the first descendants where $E_S>2H$, or just below the
last level needed. On terminal intervals $E_S\le4H$. Restart at
maximal selected intervals inside the high exits. Their total length
is at most $|T|/2$. Thus it suffices to estimate the sum over the
nonterminal intervals of one tree by $O_t((1+L)H^t|T|)$.

Write $z$ for $v_S$ without the Haar sign. Sum
$\Phi(u,z)=u^{t-2}|z|^2$ with weights $|S|$ over intervals and cells,
putting $\Phi(0,0)=0$. On passing to the spatial children first keep
both the frequency cells and the center $c_S$ fixed. The average gain
in $\Phi$ is at least $c_t u^{t-2}|v_S|^2$. For $t=2$ this is the
parallelogram identity. In general, putting $b=2-t$, the second
derivative in a direction $(r,h)\in\R\times\mathbb C$ is
\[
 u^{-b}\big(2|h|^2-4b(r/u)\operatorname{Re}(\overline z h)
       +b(b+1)(r/u)^2|z|^2\big)
 \ge \frac{2(1-b)}{1+b}u^{-b}|h|^2.
\]
The two child masses are at most $2u$ and the two complex averages
are $z\pm v_S$. This proves the gain, by continuity also at zero.

We must pay for moving the center on each child and merging
frequency cells. For the latter operation write $u_1\ge u_2$ for
the two masses. The complex averages add. Since $|z_i|\le u_i$,
the loss is at most
\[
 C_t u_1^{t-1}u_2\lesssim_t (u_1+u_2)^t-u_1^t-u_2^t.
\]
Indeed the gradient of $\Phi$ on $|z|\le u$ is $O_t(u^{t-1})$.
These increases of the power sum \eqref{energy} telescope, with
terminal value at most $(4H)^t|T|$ after summing in $\gamma$.

For the change of center on $S'$ let $\mu=\av_{y\in S'}\mu_{\gamma,y}$
and $u'=\mu(W)$. Expanding the square, the change in $\Phi$ is at most
\[
 2\pi L(u')^{t-2}\int_{W\times W}\frac{|a-a'|}{w}\,d\mu(a)d\mu(a').
\]
Group distinct pairs by their smallest common dyadic cell
$U\subseteq W$ of width $2^{-l}w$. If its children have masses
$u_1,u_2$, their contribution is at most
\[
 C L 2^{-l}(u')^{t-2}u_1u_2
 \lesssim_t L2^{-l}\big((u_1+u_2)^t-u_1^t-u_2^t\big).
\]
For fixed $l$ these are precisely the mergers on the spatial
children in \eqref{energy} with all frequency widths reduced by
$2^{l+1}$. They satisfy the same terminal bound. Sum in $l$.
Since $0\le\Phi(u,z)\le u^t$, telescoping now gives
\eqref{linepower}.
\end{proof}

\begin{proof}[Proof of \eqref{graphline}]
For the index $P'$ and $y=x_k$, use the frequency measure which
assigns to $W=W_k$ the mass
\[
  \av_{x'\in I}|g_0(x',y)|\nu^g_{(x',y)}(C)
       \1_{\{a'\in P',\ a_k\in W\}} .
\]
In the complex measure replace $|g_0|$ by
\[
 g_0 e(a'\cdot(x'-z_I))\prod_{i<k}\phi_{I_i}(x_i)e(n_i\theta_i/4).
\]
Its variation is dominated up to a fixed constant by the positive
measure. For the selected $K$ we have $E_K\le D/c_0$ by
the term of $d_Q(C)$ with no enlargement.

Expand $\phi_K$ into Haar signs on subintervals $S$ of $K$.
There is no constant term and the coefficients at relative depth
$l$ have modulus $O(2^{-l})$. For each fixed $l$ let
$K$ be the $l$th ancestor of $S$, using the same lift of the grid
to the line throughout. Set
\[
 w=|K|^{-1},\qquad c_S=z_K-\frac{n_k}{4w}.
\]
Then $|c_{S'}-c_S|\le(1/4+|n_k|/8)/w$ on passing to a child.
Moreover the vertical phase in \eqref{A} is exactly
\[
 e(a_k(y-z_K))e(n_k\theta_k/4)
   = e(-n_k l(W)/(4w))e(a_k(y-c_S)).
\]
The first factor is constant. Thus the Haar average is bounded by
$b_S=|v_S|$ up to a fixed constant.
For the $S$ at depth $l$ in $K$ take expectation with weights
$|S|/|K|$, denoted by $\mathbb E$. With $u_K,u_S$ the masses
at the two levels,
\[
    u_K^{t-2}(\mathbb E b_S)^2
       \le \mathbb E(u_S^{t-2} b_S^2).
\]
This follows by weighted Cauchy--Schwarz and
$\mathbb E u_S^{2-t}\le u_K^{2-t}$. Thus the squared cost
at depth $l$ is bounded, using \eqref{linepower} with $H=2^lD/c_0$,
by
\[
 C (1+|n|)^2 2^{-2l}(2^lD)^t \left|\bigcup K\right|.
\]
Indeed $E_S\le2^l E_K$, $|S|w=2^{-l}$, and each $S$ has
just one ancestor at the prescribed depth. Sum the square
roots in $l$ to prove \eqref{graphline}.
\end{proof}

\begin{proof}[Proof of \eqref{gside}]
For each list sum \eqref{graphline} over $C$, using \eqref{list}
on the tops and the bound for their total length, and then over
the fixed transverse boxes $I$ with weights $|I|$. Each direction uses its own transverse coordinates. We obtain
\begin{equation}\label{graphD}
 \sum_{Q,P}|Q|\sum_{C\in\mathcal C^i_{Q,D}}
              u_{QP}(C)^{t-2}|A_{QP}(C)|^2
 \lesssim (1+|n|)^2 J^{k-1}D^{t-1-\kappa_0}|\Om_\Lambda|.
\end{equation}
Here each of the $J^{k-1}$ transverse choices of levels costs at most the measure
of $\Om_\Lambda$ after summation of the top lengths.

For each tile decompose disjoint test boxes by Lemma~\ref{ranklemma} and fix
one $D,i$. Write $\mathcal L$ for the pieces used at that
precision in that list. These pieces are disjoint, so
$\sum_{C\in\mathcal L}u_{QP}(C)\le p_{QP}$. Put $r_0=2/(3-t)$,
so $2/r_0-1=2-t>\delta$. H\"older gives
\[
 \left(\sum_{C\in\mathcal L}|A_{QP}(C)|^{r_0}\right)^{2/r_0}
 \le p_{QP}^{2-t}
       \sum_{C\in\mathcal L} u_{QP}(C)^{t-2}|A_{QP}(C)|^2 .
\]
Regrouping pieces within each test box costs at most
$C D^{-\kappa_0}$ in norm. Enlarge the last sum to the full
list and use $p_{QP}\le2$ and \eqref{graphD}. By Minkowski,
the square root of the left side of \eqref{gside} is bounded by
\[
 C(1+|n|)(J^{k-1}|\Om_\Lambda|)^{1/2}
     \sum_D D^{(t-1-\kappa_0)/2-\kappa_0}.
\]
The exponent is $27/2000>0$, proving \eqref{gside}.
\end{proof}

\smhead{A fixed scale estimate}
We explain how much \eqref{gside} already gives. The following
form of the Hausdorff--Young inequality will also be used in the
proof of \eqref{fside}. Recall $u_0=9/5$, $s=19/10$.

\begin{lemma}\label{orderedHY}
Let $U$ be a unit cube in $\R^n$, $h\in L^{u_0}(U)$ and
$c:U\to\R^a$ measurable. For $\gamma\in\Z^n$ set
\[
 \mu_\gamma(E)=\int_{U\cap\{c(z)\in E\}} h(z)e(-\gamma\cdot z)\,dz.
\]
Then
\[
       \|(V^s\mu_\gamma)_\gamma\|_{\ell^{u_0'}}
                     \lesssim_{a,n}\|h\|_{u_0},
\]
where the variation uses disjoint boxes, chosen separately for
each $\gamma$.
\end{lemma}

\begin{proof}
Order the points of $U$ by each coordinate of $c$, breaking ties
by position, and bisect each order successively with respect to
$|h|^{u_0}dz$. In each order an interval is a union, up to a null
set for this measure, of at most two pieces per depth. For fixed
depths $(l_1,\ldots,l_a)$ all intersections $B$ of the corresponding
pieces are disjoint and have mass at most
$2^{-\max l_i}\|h\|_{u_0}^{u_0}$. A test box uses at most $2^a$
such intersections. Disjoint test boxes use disjoint intersections
of positive mass. Thus at these depths we can bound the variation
by a constant times the $\ell^s$ norm over all $B$.
Since $u_0<s<u_0'$, Minkowski and Hausdorff--Young give
\[
 \left\|\left(\sum_B|\widehat{h\1_B}(\gamma)|^s\right)^{1/s}
       \right\|_{\ell^{u_0'}_\gamma}
 \le\left(\sum_B\|h\1_B\|_{u_0}^s\right)^{1/s}
 \le 2^{-(\max l_i)(1/u_0-1/s)}\|h\|_{u_0}.
\]
Sum over the depths.
\end{proof}

For fixed $Q$ this gives
\begin{equation}\label{crudeinput}
 \left(\sum_P(V^{q_0} B_{QP})^{u_0'}\right)^{1/u_0'}\lesssim 1.
\end{equation}
Indeed in \eqref{B} set $z_i=(y_i-z_{I_i})/|I_i|$ and split
into unit cubes. The frequencies $l(W_i)|I_i|$ are integers
up to a common translation, absorbed in $h$. Take $c=(q,b)$.
The tests in $b$ impose a box depending on $P$, so disjoint
boxes in $q$ still give disjoint boxes in $(q,b)$. Use
$q_0\ge s$. The sum of the $L^{u_0}$ norms over the cubes
is bounded by rapid decay and \eqref{tail}. In fact on the cube
with integer index $l$ one can take out $\prod_i(1+|l_i|)^{-2}$
and still retain the weight $\chi_Q^{30}$ in the $u_0$th power.

Since $\sum_P p_{QP}\le2$, we obtain from \eqref{crudeinput}
by H\"older with exponents $10/9$ and $10$ and the inclusion
$\ell^{u_0'}\subset\ell^{20}$ that
\[
 \sum_{Q,P}|Q|p_{QP}^{9/10}(V^{q_0}B_{QP})^2
                 \lesssim J^k|\Om_\Lambda|.
\]
Combining this with \eqref{gside} by Cauchy--Schwarz bounds the
ordered form in this group by $O((1+|n|)J^{k-1/2}|\Om_\Lambda|)$.
As in Section~\ref{pair} this gives
\[
                 \|M_N\|_{2\to2}\lesssim_d J^{m+1/4}
                  \qquad(d=2m+1).
\]
In particular we have the exponent $5/4$ in three dimensions.
The remaining task is to save a factor $J$ in the estimate for
the input, allowing the linear term in $\WW$.

\section{The estimate for the input function}\label{other}

We now prove \eqref{fside}. For a given spatial rectangle the
function $f_0$ will be restricted to one of the boxes in
Lemma~\ref{ranklemma}. We first reduce the variation to a maximum
over this list. The ability to take the maximum before summing the
squares of the coefficients will be important.

Write $b^i_{QP,D}=\max_{C\in\mathcal C^i_{Q,D}}|B_{QP}(C)|$,
using zero for an empty list.
For disjoint test boxes the pieces used are themselves
disjoint. Minkowski's inequality and Lemma~\ref{ranklemma} imply
\begin{equation}\label{listvar}
 V^{q_0} B_{QP}\lesssim
    \sum_{D,i}D^{-\kappa_0-(1+\kappa_0)/q_0} b^i_{QP,D}.
\end{equation}
Indeed at a fixed $D,i$ the maximum number of pieces in a single
test box is $O(D^{-\kappa_0})$, and the number of test
boxes receiving a piece is at most the list size. Taking $S=K$
in \eqref{list} bounds this size by $O(D^{-1-\kappa_0})$.

\smhead{Reduction to one direction}
We show
\begin{equation}\label{oneD}
 \sum_{Q,P}|Q|\WW(p_{QP},b^i_{QP,D})
                   \lesssim J^{k-1}D^{1/20}|\Om_\Lambda|.
\end{equation}
For a nonnegative sequence $a_l$, the function
$W(t)=\min(ct,dt^2)$ satisfies
$W(\sum_{l\ge0} a_l)\lesssim\sum_{l\ge0}(1+l)^2W(a_l)$.
Separate the indices according to which term is smaller and use
Cauchy--Schwarz for the quadratic group, combining the two groups
by $W(2t)\le4W(t)$. Also $W(bt)\le b^2 W(t)$ for $b\ge1$.
Hence \eqref{oneD} implies \eqref{fside} by \eqref{listvar}, since
$2\kappa_0+2(1+\kappa_0)/q_0<1/20$.

We state the packet estimate in the form we shall need.
Here $D$ is the mass scale and $P_0$ is one of the spatial tops
in Lemma~\ref{ranklemma}. The index $\gamma$ will specify a transverse
frequency box and the label $\rho$ will specify the restriction of
the input. The distinction is that we sum over $\gamma$ and take
a maximum over $\rho$.

\begin{lemma}\label{direct}
Use finitely many copies indexed by $\gamma$, each with a finite set
of tiles $(K,W)$, dyadic intervals of reciprocal lengths on the
real spatial and frequency lines with $K\subseteq P_0$. Use
fixed translated grids. Each $K$ has a finite list of allowed
labels $\rho$ satisfying \eqref{list} with $\rho$ in place of $C$
and $1.01$ in place of $1+\kappa_0$.
Let $\mu_{\gamma,v}$ be finite positive frequency measures and set
$p_{\gamma,K,W}=\av_{v\in K}\mu_{\gamma,v}(W)$.

Write $F_{\gamma,\rho}(v,t)$ for a family of cumulative functions
of finite complex measures in $t$ on a common finite set,
with the convention $F(v,t)=\int_{b<t}dF_v(b)$.
Write $H_{\gamma,\rho}(v)$ for the supremum norm plus
$s$-variation in $t$, $s=19/10$. Use any one of the tests
\[
 B_W F(v)=F(v,l(W)-20|W|),\qquad F(v,+\infty),\qquad
             \int_W dF_v .
\]
A packet $w_{K,W}$ has Fourier support within $2|W|$
of $\xi_W=l(W)-A|W|$, $300\le A\le600$ fixed. After
demodulation by $\xi_W$ and $L^2$ rescaling to unit length
about the midpoint of $K$, assume uniform Schwartz bounds.
It may depend on $\gamma,\rho$. Put
\[
 b_{\gamma,K,W}=|K|^{-1/2}
   \max_{\rho\ {\rm allowed\ at}\ K}
            |\langle B_WF_{\gamma,\rho},w_{K,W}\rangle|,
\]
taking zero on an empty list.
The hypotheses used here are
\begin{align}
 &G_1(v)=\sum_\gamma \mu_{\gamma,v}(\mathbb R),\qquad
     \int_{\mathbb R}(G_1+G_1^s)\lesssim |P_0|, \label{dirg}\\
 &\left(\sum_\gamma H_{\gamma,\rho}(v)^{u_0'}\right)^{1/u_0'}\lesssim L_\rho(v),
 \qquad \sum_\rho \int L_\rho^{u_0}
                        \lesssim D^{-1.01}|P_0|,\label{dirf}\\
 &\inf_{v\in K}M_1(L_\rho^{u_0})(v)\lesssim1
                  \quad\text{when $\rho$ is allowed at $K$},\label{dirm}
\end{align}
where $M_1$ is the uncentered maximal operator on the line.
Then
\begin{equation}\label{dirbound}
 \sum_{\gamma,K,W}|K|\WW(p_{\gamma,K,W},D^{1/u_0} b_{\gamma,K,W})
                         \lesssim |P_0|D^{1/20}.
\end{equation}
\end{lemma}

\begin{proof}[Deduction of \eqref{oneD} from Lemma~\ref{direct}]
Take any direction $i$ and permute the axes to put it last.
Fix $I,D$ and one collection with top $P_0$ in \eqref{list}.
A copy corresponds to a transverse frequency box
$P'=\prod_{j<k}W_j$ meeting the range of $a'$, indexed by the
vector of its cell indices $\gamma\in\Z^{k-1}$. There are only
finitely many. The tiles use $W=W_k$, and $v=y_k$.

\smhead{The frequency measures}
On $P_0$ put
\[
 \mu_{\gamma,v}(S)=\av_{x'\in I}|g_0(x',v)|
       \1_{\{a'(x',v)\in P',\ a_k(x',v)\in S\}}
\]
and put zero elsewhere. Their tile averages are $p_{QP}$.
Condition \eqref{dirg} follows from Jensen on $I$ since
$I\times P_0$ belongs to our group.

\smhead{The input labels}
For each $C$ use maximal intervals $T$ in the collection with
$C$ on their lists. With $v=y_k$ put
\[
 h_C(v)=\frac1{|I|}\int_{\mathbb R^{k-1}}
        \chi_I(y')^{30}|f_0(y',v)|^{u_0}\nu^f_{(y',v)}(C)\,dy',
 \qquad
 \omega_T(v)=(1+((v-z_T)/|T|)^2)^{-30}.
\]
For every such $T$ and in fact every eligible $K$ in place of $T$,
\begin{equation}\label{birth}
       \int_{\mathbb R}\omega_T^{u_0} h_C\lesssim D |T|.
\end{equation}
This is \eqref{tail} and the mass bound on $C$.
Use $\rho=(C,T)$ and $L_\rho^{u_0}=D^{-1}\omega_T^{u_0}h_C$.
Give this label to all eligible descendants $K$ of $T$ including
$T$ itself, except that we restart on maximal eligible descendants
entirely in the set where $M_1(L_\rho^{u_0})$ exceeds a sufficiently
large constant. These descendants become new $T$'s for the same $C$
with their own weights. By \eqref{birth} and the weak maximal
inequality their total length is at most $|T|/2$, and $T$ is not
itself exceptional. Repeat. This gives \eqref{dirm}.

The bound \eqref{list} persists for the labels $(C,T)$.
Indeed fix $C,S$ and a maximal eligible $K\subseteq S$ for $C$.
Only its own label and restarts inside it need be counted on $K$.
The first restarts below $K$ are disjoint and subsequent lengths
decrease geometrically, so the total is at most $3|K|$ including
its own label. Sum over the maximal $K$ and then over $C$.
Using $S=P_0$ now gives $\sum_\rho |T|\lesssim D^{-1.01}|P_0|$,
so \eqref{birth} proves the integral bound in \eqref{dirf}.

\smhead{The horizontal coefficients}
For $y=(y',v)$ take
\begin{equation}\label{hcoef}
 F_{\gamma,\rho}(v,t)=\frac{D^{-1/u_0}\omega_T(v)}{|I|}
   \int_{\mathbb R^{k-1}} f_0(y)\nu^f_y(C)\1_{\{b_k(y)<t\}}
        \prod_{j<k} U_{I_j,W_j}(y_j)\sigma_{W_j}(b_j(y))\,dy' .
\end{equation}
The jumps are on a common finite set since $b_k$ is bounded
and integer valued. Taking $B_{W_k}$ gives exactly the three
possibilities in \eqref{sign} after expansion.
The conjugate packet in the vertical integral is
\[
       |K|^{-1/2} U_{K,W_k}(v)/\omega_T(v).
\]
The reciprocal is a polynomial of bounded degree. It preserves
the Fourier support, and on the scale of $K\subseteq T$ its
derivatives in normalized coordinates have uniform polynomial
growth. The packet bounds therefore hold. This exact removal
of the weight avoids any discontinuity from localization.
In particular $D^{1/u_0} b_{\gamma,K,W_k}=b^k_{QP,D}$.

For the remaining bound in \eqref{dirf} apply
Lemma~\ref{orderedHY} to \eqref{hcoef} for fixed $v$, taking
$c=(b_1,\ldots,b_k)$ and $z_j=(y_j-z_{I_j})/|I_j|$ for $j<k$.
The transverse tests give a fixed box for each $\gamma$.
Increments in $t$ give disjoint intervals in $b_k$ and hence
disjoint boxes in $c$. The supremum norm uses a single box.
The shift of $l(W_j)|I_j|$ from $\gamma_j$ is common to all cells
and can be absorbed into $h$. Split the transverse space into
unit cubes and sum by rapid decay, using $(\nu^f_y(C))^{u_0}\le\nu^f_y(C)$.
Explicitly, on the cube with integer index $l\in\Z^{k-1}$ the
$L^{u_0}$ norm with the packet factors is at most
$C_k\prod_j(1+|l_j|)^{-2}$ times the same norm with weight
$\prod_j(1+|z_j|)^{-30/u_0}$ and without the packets. This proves
the first bound in \eqref{dirf}.

Apply \eqref{dirbound} and multiply by $|I|$. For fixed $I$ the
top lengths are bounded by a constant times the measure of the
union of admissible $K$. At each of the $J^{k-1}$ choices of
transverse scales the sum of these measures times $|I|$ is at
most $|\Om_\Lambda|$. This proves \eqref{oneD} in every direction
and hence gives \eqref{fside}.
\end{proof}

\section{Trees of packets}\label{trees}
We devote Sections~\ref{trees}--\ref{sumsect} to the proof of
Lemma~\ref{direct}. The main difficulty is
that the maximizing label can change from tile to tile. We first
obtain estimates for one tree. We then select trees using the
size and density arguments of \cite{LT,L}, with an additional
estimate for the simultaneous choice of labels in
Section~\ref{multisize}.
Suppress the copy index. Write $P=(K,W)$, $w=|W|=1/|K|$,
and $\chi_K(y)=(1+|y-z_K|/|K|)^{-1}$. Allow packet centers
$\xi_P=l(W)\pm Aw$, with a fixed sign and $80\le A\le2100$.
Unless specified otherwise the packets have the bounds in
Lemma~\ref{direct}. Work with one residue class of $\log_2 w$
modulo $100$ at a time. There are only finitely many tiles.
Write
\[
 W^{[a]}=[l(W)-aw,l(W)+(a+1)w),\qquad D_*=10^{14}.
\]
A tree with top $(K_T,\xi_T)$ consists of any tiles with
$K\subseteq K_T$ and $\xi_T\in W^{[D_*]}$.
Call tiles with $\xi_T\in W^{[4]}$ central.
For coefficients $c_P$ the size is the supremum of
\[
 \left(|K_T|^{-1}\sum_{P\in T}|c_P|^2\right)^{1/2}
\]
on trees consisting of central tiles. We also use the size on
\emph{separated} trees, defined instead by
$|\xi_P-\xi_T|\ge20w$, and the size on all trees with no extra
condition. Each size, denoted by $\lambda$ when the convention
is clear, bounds $|c_P|/|K|^{1/2}$. One may take dyadic tops
in the supremum. Arbitrary top intervals give the same bound by
partitioning into maximal dyadic subintervals. In the selection
arguments we choose dyadic tops before enlarging them.

\smhead{Variation on one tree}
We need $q>2$ with $q'>s$ for the pairing with the input.
Take $q=41/20$, $p=q'=41/21>s=19/10$. Write $V^q$ for the
sum of the supremum norm and the $q$-variation seminorm, that is,
\[
 V^q(h)=\sup_t|h(t)|+
     \sup_{t_0<\cdots<t_\ell}
        \left(\sum_{j<\ell}|h(t_{j+1})-h(t_j)|^q\right)^{1/q}.
\] For a cumulative function $F$ and a test $h$,
\begin{equation}\label{young1}
             \left|\int h\,dF\right|\lesssim V^s(F)V^q(h).
\end{equation}
Indeed, on the ordered support $b_1<\cdots<b_\ell$ of $dF$ write
$h(b_j)=h(b_1)+\sum_{i<j}(h(b_{i+1})-h(b_i))$.
Apply the one-dimensional argument of Section~\ref{pair}
to this strict comparison, since $1/s+1/q>1$.

On a separated tree group tiles by the integer offset of $W$
from the cell of width $w$ containing $\xi_T$. There are boundedly
many groups. Within one group let
$S_w=\sum_{P:\,|W|=w}c_P v_P$ for packets $v_P$.
For any interval $J_0$ we have
\begin{equation}\label{scalevar}
 \int_{J_0}V^q_u\left(\sum_{w\le u} S_w\right)
               \lesssim |J_0|^{1/2}\left(\sum_{P}|c_P|^2\right)^{1/2}.
\end{equation}
This is the separated spectrum case of the type of estimate
considered in \cite{V}.
Since the spectra are separated, we need only a weak form of
L\'epingle's martingale inequality \cite{Le}. We give the details.
Demodulate by $\xi_T$ and let $h$ be the resulting full sum.
The spectra are at distances between $18w$ and $(D_*+2200)w$
from zero, disjoint by the residue convention. Thus
$\|h\|_2^2\lesssim\sum|c_P|^2$ by spatial decay at each width.

Compare the partial sums through $u$ to the averages of $h$
on dyadic intervals of length $1/u$, averaged over a common
uniform translation of the grid modulo its largest length.
The latter operator has multiplier
$m(\xi/u)$, $m(t)=(\sin(\pi t)/(\pi t))^2$. The differences
have square sum in $L^2$ bounded by $C\|h\|_2^2$. Indeed for
$\xi$ in the spectrum at width $w$,
\[
 \sum_{u\ {\rm dyadic}}|\1_{\{w\le u\}}-m(\xi/u)|^2\lesssim1
\]
by the two geometric tails and $|\xi|\asymp w$. Use Plancherel.
Variation of these errors is bounded pointwise by a constant
times their square function.

It remains by convexity to prove the same integral estimate for
the dyadic averages $h_n$ on one translated grid at finitely
many successive levels. Starting at the first level, stop each
time the average changes from the last stopped value by more
than $a>0$. The number $N_a$ of stops after the first satisfies
$a^2\int N_a\le\|h\|_2^2$ by orthogonality of the stopped
differences. Indeed each is a sum of martingale differences
multiplied by indicators determined at the preceding level,
using disjoint ranges and including the last unfinished range.
Every increment of modulus greater than $2a$ contains a stop
after its starting index. Thus on $\{\sup_n|h_n|\le b\}$ the
$q$th power of the variation is at most
\[
       C_q\left((\sup_n|h_n|)^q+
               \sum_{a\le b,\ a\ {\rm dyadic}} a^q N_a\right).
\]
The maximal function has weak $L^2$ bound by disjoint first
crossings. Since $q>2$, integration of the sum and Chebyshev
give $|\{V^q(h_n)>2b\}|\lesssim_q b^{-2}\|h\|_2^2$
(use the variation seminorm separately from the supremum).
Integrating this distribution bound on $J_0$ proves \eqref{scalevar}.

We use two consequences for functions of a real label $b$.
First, on a central tree with the negative displacement of
Lemma~\ref{direct}, one has
\begin{equation}\label{threevar}
 \int_{J_0} V_b^q\left(\sum_{P\in T} c_P v_P(y) R_W(b)\right)dy
         \lesssim |J_0|^{1/2}\left(\sum_{P\in T}|c_P|^2\right)^{1/2},
\end{equation}
where $R_W(b)$ is $1$, $\1_{\{b<l(W)-20w\}}$ or $\1_W(b)$.
The threshold is below $\xi_T$ by between $15w$ and $25w$,
so it is ordered in $w$. For $\1_W$ the estimate holds on
every tree, even without separation. For offsets zero or
$\pm1$, both endpoints of $W$ are monotone in $w$, each in
its own direction, by nesting of the cells containing $\xi_T$.
Write the indicator as a difference of two steps and apply
\eqref{scalevar}, since these tiles are separated. For every other
offset any $b$ belongs to boundedly many cells by its distance
to $\xi_T$. At the two endpoints of each increment there are
therefore boundedly many terms. Each indicator changes at most
twice on an increasing sequence, so the variation is bounded by
$C(\sum_w |S_w|^2)^{1/2}$. Use the one-width bound.

Second, take disjoint consecutive intervals $(t_j,t_{j+1})$.
For each $j$ take the entire sum for the cell $W$ containing $t_j$
at every dyadic width satisfying $1000w\le t_{j+1}-t_j$.
An alternative rule takes just the largest such width or none.
For upper endpoints reflect the entire construction.
We assume that every selected packet center lies at least $80w$
inside the interval. This assumption does not allow deleting
individual widths. For a tree of
separated size at most $\lambda$, the supremum over these choices
of the $\ell^q_j$ norm of the corresponding sums of $c_P v_P$
has integral $O(\lambda |K_T|)$ on $3K_T$.
Indeed the tiles failing separation have $\xi_T$ inside the
selected interval. Only one $j$ is possible, and $|t_j-\xi_T|$
is comparable to $w$ for the lower endpoint convention. Thus
boundedly many widths occur, at cost $O(\lambda)$ pointwise.
For the separated tiles use the same offset groups as above.
In one group the widths for a given $j$ form a bounded number
of intervals of scales, ignoring widths with zero sum. For
$w>|t_j-\xi_T|$ the cells of $t_j,\xi_T$ are equal or adjacent,
with at most one change as they merge. For smaller $w$ membership
requires $|t_j-\xi_T|\le (D_*+1)w$, giving boundedly many other
widths. The length cutoff truncates this set. These sets are
disjoint over $j$ since the distance to the next endpoint is at
least $1000w$. Now apply \eqref{scalevar}. With finitely
many tiles there are only finitely many nonzero selection
patterns after omitting empty components, so the supremum is
measurable.

\smhead{Density}
For nonnegative frequency measures $\mu_y$ put
\[
 \den(P)=\sup_{K'\supseteq K,\ W'\subseteq W^{[D_*]}}
          |K'|^{-1}\int \chi_{K'}^{20}\mu_y(W')\,dy .
\]
The supremum uses dyadic pairs of reciprocal lengths. Spatial
ancestors may be capped at any fixed dyadic length at least
twenty times the largest spatial interval used.
For several copies use their own measures, writing
$G(y)=\sum_\gamma\mu_{\gamma,y}(\R)$. Tiles with density above
$d/2$ have a covering by trees with total top length at most
\begin{equation}\label{density}
                    C_u d^{-u}\int G^u,\qquad u\ge1 .
\end{equation}
Indeed each tile has a witness with
$\int_{2^{h+2}K'}\mu_y(W')\,dy\gtrsim 2^{10h}d|K'|$ for some
$h\ge0$, by summing over spatial annuli. For fixed $h$ and copy
select disjoint $2^{h+2}K'\times W'$ greedily in decreasing
order of $|K'|$. A rejected rectangle meets a selected one whose
frequency cell is contained in its own. Thus the tiles are
covered using the tops $3\cdot 2^{h+2}K'$ with any frequency in
the corresponding selected cell $W'$.
Jensen gives
$\int_{2^{h+2}K'}\mu_y(W')^u\,dy\gtrsim_u 2^{(9u+1)h}d^u |K'|$.
At each point the selected powers sum to at most $G^u$.
The cost in top length for this $h$ is therefore at most
$C_u 2^{-9uh}d^{-u}\int G^u$. Summing gives \eqref{density}.

\begin{lemma}\label{oneT}
Suppose a tree has density at most $d$, meaning this holds
for every tile. On its noncentral tiles one has
\begin{equation}\label{positiveT}
          \sum_{P\ {\rm noncentral}}\int_K \mu_y(W)\,dy
                              \lesssim d|K_T|.
\end{equation}
For each of the next two sums use arbitrary increasing endpoints
$t_j=t_j(y)$ and testing functions $m_j(y)$. Take $\mu_y$ to
put mass $|m_j|^p$ at both ends of each interval.
\begin{enumerate}
\item Pair the sums selected by the interval length rule above
with the $m_j$ and integrate. The absolute value is at most
$C d^{1/p}\lambda |K_T|$ with the separated size.
\item Pair the successive differences at $t_j,t_{j+1}$ of
$\sum c_P v_P\1_W(b)$ with the $m_j$ and integrate. The same
bound holds using the size on all trees.
\end{enumerate}
Finally, let $c_P=\langle B_WF,w_P\rangle$ for a common $F$ and a fixed test of
Lemma~\ref{direct}, with $V^s(F_y)\le \alpha\1_E(y)$ and
$\inf_K M_1\1_E\le u\le1$ on the tiles. Then their central size
is at most $C\alpha u$.
\end{lemma}
\begin{proof}
We give one spatial argument for all the assertions.
For the density estimates partition the tree into the central
tiles and those on each of the two other sides of $\xi_T$.
For the size estimate start with a central tree,
without this partition. For the portion considered, partition the
line into maximal dyadic intervals $U$ such that $3U$ contains
no spatial interval of the portion, capping lengths at a dyadic
number in $[|K_T|,2|K_T|)$. The intervals meeting $3K_T$ have
total length $O(|K_T|)$.

To prove the size estimate, sum $|c_P|^2$ by pairing the
synthesis with the data. By \eqref{young1} the pointwise test is
bounded by $\alpha\1_E$ times the variation in \eqref{threevar}.
In the two endpoint estimates, each packet is tested at most
twice, with at least one endpoint in its cell in each test.
Thus the total absolute testing weight for one packet is at most
$C\mu_y(W)^{1/p}$.

For a packet the integral against this last weight, including
the coefficient and leaving a factor $\chi_K^{10}$ for additional
decay, is $O(d^{1/p}\lambda |K|)$ by H\"older and density at $K$.
For the size test the corresponding bound is
$O(\alpha u\lambda |K|)$ by the maximal function assumption.
For \eqref{positiveT} use $d|K|$ and support on $K$.
These estimates sum directly outside $3K_T$ by the extra decay.
On $U$ they also sum for $|K|\le100|U|$, with $|U|$ replacing
$|K|$ on the right. Indeed at a fixed size the intervals have
bounded overlap and for $|K|\le |U|$ they are at distance at least
$|U|$ from $U$, giving geometric decay.

If larger terms remain, maximality gives a tile with
$K_0\subset 3\,\mathrm{parent}(U)$, hence $|K_0|\le6|U|$.
For size this gives $|E\cap U|\lesssim u|U|$ by testing the
maximal function on an interval containing $K_0$ and $U$.
For density, all frequency cells of the larger terms lie in
$W_0^{[D_*]}$ and within $(D_*+1)/(100|U|)$ of $\xi_T$.
For the central portion use its margin in $W_0^{[D_*]}$.
For the other portions the cells are on the same side of
$\xi_T$ as $W_0$, where there is room at least $D_*/(6|U|)$.
Cover their union by boundedly many dyadic cells of length
$1/|K'|$ contained in $W_0^{[D_*]}$, with $K'$ the ancestor
of $K_0$ of length between $6|U|$ and $12|U|$. This is possible
by dyadic alignment. The integral over $U$ of the mass of this
union is $O(d|U|)$ by density at the witness. For
\eqref{positiveT} each frequency occurs at boundedly many widths
since its distance to $\xi_T$ is between $4w$ and $(D_*+1)w$.
This proves the positive bound.

For the remaining sums fix the endpoint choices temporarily.
After demodulation by $\xi_T$, the oscillation across $U$
of the large terms in the relevant variation or $\ell^q$ norm
is at most $C\lambda\sum_{|K|>100|U|}|U|/|K|\lesssim\lambda$,
summing over sizes. This follows by the derivative bounds,
bounded overlap at a size, and the bounded variation of
each individual test. Thus the norm is at most $C\lambda$
plus the infimum on $U$ of the maximal expression estimated
above, using arbitrary truncations to the larger spatial
sizes. Such truncations are covered by the same scale
variation bound. Write $H_T$ for this majorant without the
$C\lambda$ term, so that $\int_{3K_T}H_T\lesssim
\lambda |K_T|$, also on any fixed enlargement of $3K_T$.
The comparison is valid for endpoints depending on $y$ since
they were frozen before taking the infimum.

In the endpoint estimates apply H\"older over the relevant
indices and $U$ to get $C d^{1/p}|U|(\lambda+\inf_U H_T)$.
For size the bound is $C\alpha u |U|(\lambda+\inf_U H_T)$.
Sum using $|U|\inf_U H_T\le\int_U H_T$ and disjointness.
In the latter case take the supremum
over trees to get $\lambda^2\lesssim\alpha u\lambda$, as desired.
\end{proof}

\section{Selection and two auxiliary estimates}\label{select}

\smhead{Ordinary coefficients}
We describe the selection used twice below. Suppose the size
is at most $\lambda$ and we wish to reduce it to $\lambda/2$.
For the central size with negative displacement choose a central
tree of energy above $\lambda^2|K_T|/4$ with smallest possible
top frequency. A finite set of representatives suffices since
there are finitely many membership tests. Remove \emph{all}
tiles with $K\subset C K_T$ and $\xi_T\in W^{[D_*]}$, for
$C\ge100$, and repeat. These removed sets are trees. Keep the
original selected trees, whose union is denoted by $\FF$, and
put $Z=\sum_T |K_T|$ before enlargement. For the separated
size make two passes, using first trees with $\xi_T>\xi_P$
throughout, then those with $\xi_T<\xi_P$, reversing the order
of the top frequencies for the second pass. Use threshold
$\lambda^2|K_T|/8$ in each pass, since one sign carries at
least half the energy. In each pass,
\[
 \lambda^2 Z/8\le\sum_{P\in\FF}|c_P|^2\le\lambda^2 Z .
\]
If $P\in T$, $P'\in T'$, $w>w'$ and
$|\xi_P-\xi_{P'}|\le10w$, then
\begin{equation}\label{sep}
             K\cap (C/2)K_{T'}=\varnothing .
\end{equation}
Indeed $|\xi_{T'}-\xi_{P'}|\le(D_*+2200)w'\ll w$, so
$\xi_{T'}$ comes before $\xi_T$ in the order of this pass and
belongs to $W^{[D_*]}$. Deleting tiles can only reduce the
set of eligible tops, so $T'$ must have been chosen first.
If $K$ met $(C/2)K_{T'}$ it would be contained in $C K_{T'}$,
and $P$ would have been removed with $T'$.

For arbitrary packets on these tiles and any partition
$\FF=\bigsqcup_\rho\FF_\rho$ we have
\begin{equation}\label{syn}
       \sum_\rho\left\|\sum_{P\in\FF_\rho}c_P w_P\right\|_2^2
                  \lesssim\lambda^2 Z .
\end{equation}
At equal widths use bounded frequency overlap and spatial decay.
For unequal widths fix $P'\in T'$ of smaller width $w'$.
All $P$ whose spectra meet that of $P'$ have $K$ outside
$(C/2)K_{T'}$ and of bounded overlap. Indeed two such $P$
of different widths satisfy the same separation test, while
at one width only boundedly many cells are possible.
Their absolute packet sum with coefficients has integral at
most $C_1\lambda |U|$ on any interval $U$ of length at least
$|K'|$. Indeed the $K$ meeting $3U$ have total length $O(|U|)$.
For the $K$ at distance comparable to $2^j|U|$, $j\ge0$, use
their total length $O(2^j|U|)$ and the extra decay $O(2^{-3j})$
since $|K|\le |K'|$. On $(C/4)K_{T'}$ it is
$O_\nu(\lambda(|K'|/(C|K_{T'}|))^\nu)$ by summation in annuli.
Integrating against $|c_{P'}w_{P'}|$ thus costs
$O_\nu(\lambda^2|K'|(|K'|/(C|K_{T'}|))^\nu)$ by packet decay
outside this enlargement. Sum over sizes in $T'$ and then over
$T'$. We summed absolute pairings and may keep only equal-label
pairs. This proves \eqref{syn}.

For $c_P=\langle h,w_P\rangle$, use a single label and pair
\eqref{syn} with $h$. Taking $C=100$ gives total removed top
length $O(\|h\|_2^2/\lambda^2)$ for the separated size.
For the size on all trees and arbitrary coefficients, the same
selection without any enlargement or frequency ordering gives
$O(\sum|c_P|^2/\lambda^2)$ simply by disjointness of the tile sets.

\smhead{Summing trees}
Group by density $d/2<\den(P)\le d$, then repeatedly halve
the size in each group. In each resulting collection use the
shorter of the density and size covers, assigning each tile to
one tree. Subsets inherit the size and density bounds. We first
apply this rule to the two endpoint estimates of Lemma~\ref{oneT},
with $\sum_j|m_j(y)|^p\le\1_E(y)$, so $d\lesssim1$.

For the cell differences normalize $\sum|c_P|^2=1$ and use
the size on all trees. For the length rule take
$c_P=\langle h,w_P\rangle$ with $\|h\|_2=1$ and use the
separated size. In both cases the absolute pairing is at most
\[
 \sum_{d\lesssim1,\lambda}
   C d^{1/p}\lambda\min(|E|/d,\lambda^{-2})
 \lesssim |E|^{1/2}\sum_{d\lesssim1}d^{1/p-1/2}
 \lesssim |E|^{1/2}.
\]
Here and throughout, sums over densities and sizes are geometric
sums on dyadic values. For the length rule, maximizing in $m_j$
gives the integral over $E$ of the $\ell^q$ norm. For the cell
differences, maximizing also in the endpoints gives the integral
of the $q$-variation up to a constant, by starting outside all
the cells. Now \eqref{young1} and duality in the coefficients give
\begin{equation}\label{cellenergy}
 \sum_P\left|\left\langle\int_W dF_y,w_P\right\rangle\right|^2
        \lesssim\alpha^2 |E|\qquad (V^s(F_y)\le\alpha\1_E(y)).
\end{equation}

\smhead{Smooth pieces of intervals}
We specify the consequence used below. For increasing endpoints
$t_j(y)$ decompose the frequency projection on each interval
$(t_j,t_{j+1})$ as follows. Use the ordinary unshifted dyadic
grid in both orientations, independently of the grid in
Lemma~\ref{direct}. For a dyadic cell $U$ of width $u$
let
\[
 \phi_U(\xi)=\zeta((\xi-l(U))/u)
   -\zeta((\xi-l(\mathrm{parent}(U)))/(2u)),
\]
where $\zeta$ is smooth, zero below $101$ and one above $102$.
The support is in $l(U)+[100u,205u]$. For $U\ni t_j$ use all
widths up to the largest $u_0$ with $1000u_0\le t_{j+1}-t_j$.
Do the same at $-t_{j+1}$ with frequency reflected.
Telescoping leaves the smooth multiplier
\[
 \zeta((\xi-l(U^*))/(2u_0))
   +\zeta((-\xi-l(V^*))/(2u_0))-1,
\]
with $U^*,V^*$ the cells of width $2u_0$ containing $t_j,-t_{j+1}$.
It is supported inside the interval at distance at least $190u_0$
from its ends. Use this piece at the lower endpoint at width $u_0$.
After translation and scaling by its endpoint cell only finitely
many shapes occur.

For each fixed shape allow a spatial factor $A_U(y)$ depending
only on the cell, with Fourier support in $[-u,u]$ and
$|\partial_y^a A_U|\lesssim_a u^a$. Denote the sum of the resulting
operators for interval $j$ by $L_j$. The factors must be fixed
independently of the endpoints used to select the pieces. For any measurable $E$ of finite measure,
\begin{equation}\label{smooth}
                \int_E\|(L_j h(y))_j\|_{\ell^q}\,dy\lesssim |E|^{1/2}\|h\|_2 .
\end{equation}
Indeed split each multiplier smoothly into a fixed number of
pieces of length at most $u/2$, centered at fixed offsets from
the cell in units of $u$. Multiply $\wh h$ by a smooth cutoff
equal to one on the piece and supported in the concentric
interval of length $u$. Expand the product on this interval
in the basis $u^{-1/2}e(-n\xi/u)$, $n\in\Z$. The coefficients
are ordinary packet coefficients with spatial intervals
$[n/u,(n+1)/u)$. Invert each basis vector after multiplying by
the piece. The resulting packets, even after multiplication by
$A_U$, have frequency radius at most $2u$ and the required
Schwartz bounds. Their centers are at least $80u$ inside the
interval. Thus the length rule applies, using zero coefficients
for the other child parity in each endpoint shape and the
single-width option for each middle shape. The argument applies first to
finite sums. For fixed cells the synthesis series converge
pointwise by Cauchy--Schwarz and packet decay. At small widths
the applied multiplier has absolute value at most
$C u^{1/2}\|h\|_2$ by its support length. Thus one can truncate
the widths and spatial sums first and use Fatou's lemma.

\section{Selection with several inputs}\label{multisize}

We return to the negative displacement of Lemma~\ref{direct}.
Work on one copy and one residue class of widths.

\begin{lemma}\label{sync}
Choose one label $\rho(P)$ per tile and put
$c_P=\langle B_WF_{\rho(P)},w_P\rangle$. Suppose
$V^s(F_{\rho,y})\le b\1_{E_\rho}(y)$. If the central size is at most
$\lambda$, one can remove trees of total top length at most
\[
 C_\epsilon \max(1,(b/\lambda)^\epsilon)
               b^2\lambda^{-2}\sum_\rho |E_\rho|
\]
leaving central size at most $\lambda/2$, for every $\epsilon>0$.
\end{lemma}
\begin{proof}
Perform the central selection of Section~\ref{select} with
$C=C_0\max(1,(b/\lambda)^\epsilon)$. Partition the chosen tiles
$\FF$ by their labels and write $h_\rho=\sum_{P\in\FF_\rho} c_P w_P$.
Recall that $\sum_\rho\|h_\rho\|_2^2\lesssim\lambda^2Z$
and the removed top length is $CZ$. The point is to make
a single selection even if many labels occur. Selecting separately
for each label could leave a large sum of squares on one central
tree. For the constant test the
claim follows by pairing $h_\rho$ against the data and summing
by Cauchy--Schwarz. For the cell test use \eqref{cellenergy}
for each label. For the threshold $\beta_P=l(W)-20w$ we show
\begin{equation}\label{forest}
 \sum_\rho\int_{E_\rho}
 V_t^q\left(\sum_{P\in\FF_\rho}c_P w_P(y)\1_{\{t<\beta_P\}}\right)dy
 \lesssim \lambda\left(Z\sum_\rho |E_\rho|\right)^{1/2}
              + C_\nu C^{-\nu}\lambda Z .
\end{equation}
Indeed multiplying this by $O(b)$ bounds the chosen energy
from above by \eqref{young1}. Its lower bound is $\lambda^2 Z/4$.
Take $\nu>2/\epsilon$ and then $C_0$ sufficiently large to absorb
the last term. Thus it remains to prove \eqref{forest}.

\smhead{Comparison with smooth projections}
The cutoff in \eqref{forest} is at $\beta_P$ while the packet
is centered at $\xi_P$. These differ by a fixed multiple of $w$.
We first approximate the sum by projections of $h_\rho$ and then
bound the error of moving the endpoints. A projection on a very
short interval can spread a packet far outside $K$, so we also
localize the smooth projections in space.

Before choosing any endpoints, fix the following factors in
\eqref{smooth}. For each multiplier shape, width $u$ and cell $U$,
call a selected tree $T$ a witness if a chosen packet of $T$ with
$w\le10^6u$ has spectrum meeting the support of the multiplier.
Use the entire selection, over all labels. For a nonnegative Schwartz
function $\varphi$ of integral one with $\supp\wh\varphi\subset[-1,1]$ set
\[
 V_U=\bigcup_{T\text{ a witness}} (C/16)K_T,\qquad
 A_U=\1_{V_U}* (u\varphi(u\,\cdot)).
\]
These factors meet the support and derivative requirements of
\eqref{smooth}. Now choose increasing endpoints $t_j$ separately
for each $\rho,y$. We can start below all thresholds with value
$h_\rho$. The differences select the packets with
$\beta_P\in(t_j,t_{j+1}]$. Compare these sums with $L_j h_\rho$.
The contribution of the smooth sums and initial values is
\[
 \lesssim\sum_\rho |E_\rho|^{1/2}\|h_\rho\|_2
 \lesssim \lambda\left(Z\sum_\rho |E_\rho|\right)^{1/2}
\]
by \eqref{smooth}, \eqref{syn} and Cauchy--Schwarz, uniformly in $C$.
We give the comparison errors, retaining the label of each
packet throughout.

If $w\le10^6u$, replace $A_U$ by one. A multiplier applied to
$c_P w_P$ is bounded by $C_\nu |c_P||K|^{-1/2}\chi_K^\nu$ by
convolution. At each $y$ only boundedly many such pieces over
all $j,u$ meet the packet spectrum. Indeed the intervals have
length at least $10^{-3}w$, are disjoint and meet a segment
of length $4w$. Within one interval the piece is at distance
between $90u$ and $2100u$ from its defining endpoint. This
determines $u$ up to bounded factors when that endpoint is far
from the spectrum, and otherwise $10^{-6}w\le u\lesssim w$.
The packet's own tree is a witness. Thus $1-A_U$ on
$(C/32)K_T$ is $O_\nu((Cu|K_T|)^{-\nu})$. Using packet decay
elsewhere, the integrated error per packet is at most
\[
 C_\nu\lambda |K|\left(\frac{|K|}{C|K_T|}\right)^\nu .
\]
This sums in each tree by the geometric factor and bounded
overlap at each spatial size, giving $O_\nu(C^{-\nu}\lambda Z)$.

If $w>10^{12}u$, discard the masked term. For every witness
$T$, the contributing packet satisfies
\[
 |\xi_P-\xi_T|\le 2w+4200u+610\cdot10^6u<4w,\qquad
                    u\ge10^{-6}/|K_T|.
\]
The witnessing packet has smaller width, so \eqref{sep} places
$K$ outside $(C/2)K_T$. For fixed $T,u$ all such $K$ have bounded
overlap, since two packets of different widths within the indicated
distances of $\xi_T$ also satisfy \eqref{sep}. For each $P,y,u,T$
only boundedly many pieces can occur. Their defining endpoints
are within $10^{10}u$ of $\xi_T$ and the intervals for this packet's
label are disjoint of length at least $1000u$.
The convolution bound before masking is
\[
 C_\nu\lambda |K|u(1+u|y-z_K|)^{-\nu}.
\]
Since $u|K|<1$, the sum over all such packets, including
all labels, is bounded by
\[
 C_\nu\lambda\int_{\R\setminus (C/2)K_T}
            u(1+u|y-z|)^{-\nu}\,dz
\]
by the overlap just proved. This is $O(\lambda)$ everywhere and
$O_\nu(\lambda(Cu|K_T|)^{-\nu})$ on $(C/8)K_T$ after increasing
the decay exponent. Bound the mask by the sum over its witnesses of
\[
 \1_{(C/8)K_T}(y)+
 C_\nu\big(u(C|K_T|+|y-z_{K_T}|)\big)^{-\nu}.
\]
This follows by integrating the smoothing kernel on each dilated
interval separately. Integrating the product of the bounds and
summing the dyadic $u\ge10^{-6}/|K_T|$ costs
$O_\nu(C^{-\nu}\lambda |K_T|)$ after increasing the decay exponent.
Summing in $T$ completes this error estimate.

\smhead{Corrections near an endpoint}
It remains to compare each threshold selection with the unmasked
sum for $w\le10^6u$ and include the intermediate terms
$10^6u<w\le10^{12}u$. The error per packet and interval is at most
\[
             C_1|c_P||K|^{-1/2}\chi_K^{10}.
\]
Indeed all contributing widths satisfy $u\ge10^{-12}w$, so the
decay and piece count above still hold with changed constants.
A correction requires an endpoint in
$[\xi_P-5w,\beta_P]$. To see this, pieces with $u<10^{-6}w$
can meet the spectrum only within $3w$ of an endpoint. If neither
endpoint is within $5w$ of $\xi_P$, the unmasked sum reproduces
the entire packet or zero, by telescoping. A disagreement then
requires an endpoint separating $\xi_P$ and $\beta_P$.
Intervals shorter than $10^{-9}w$ have no retained pieces and at
most one contains $\beta_P$. Thus only boundedly many intervals
can require corrections for one packet.

Cover the indicated segment by cells $G$ of width $w$ at fixed
integer offsets $-605,\ldots,-20$ from $W$.
For each fixed offset the rectangles $K\times G$ are disjoint.
Indeed if $w>w'$ and $G$ meets $G'$, the smaller-width tree top
frequency lies below the larger-width top frequency and inside
$W^{[D_*]}$, by centrality and $w'/w\le2^{-100}$.
The earlier selection would have removed the larger-width tile
had their spatial intervals met.

For each label test the correction against $m_j(y)$ with
$\sum_j |m_j|^p\le\1_{E_\rho}$. Put mass $|m_j|^p$ at both
endpoints, giving a measure $\mu_y$. By the bounded count the
testing weight for one packet charged to $G$ is at most
$C_1\mu_y(G)^{1/p}$. For disjoint rectangles $K\times G$
with $|K||G|=1$ and the $G$ in a single nested dyadic grid we claim
\begin{equation}\label{postiles}
 \sum_{K,G}|K|\left(|K|^{-1}\int\chi_K^{10}\mu_y(G)^{1/p}\,dy\right)^2
             \lesssim\int\mu_y(\R)^{2/p}\,dy .
\end{equation}
This suffices by Cauchy--Schwarz first in the tiles then in the
labels, using $\sum_{\FF}|c_P|^2\le\lambda^2 Z$.

To prove \eqref{postiles} put $r=2/p>1$ and $h_G(y)=\mu_y(G)$.
For each integer $a\ge0$ choose $U$ in one of three dyadic grids
containing $2^aK$, of length $2^{a+3}|K|$, and in that same grid
choose $V\subset K$ of length $|K|/4$. At length $2^j$ the
three grids have shifts $0$ and $\pm(-1)^j2^j/3$. By spatial decay and Jensen
it suffices to bound $\sum |K|(\av_U h_G)^r$ for one grid with
loss $O((1+a)^2)$. With $V$ in place of $U$ we have
\[
 \sum |K|(\av_V h_G)^r
 \le 4\int \sum_{V\ni y}\mu_y(G)^r\,dy
 \le 4\int\mu_y(\R)^r\,dy,
\]
since the $G$ occurring at any one point are disjoint. Telescope $(\av_J h_G)^{r/2}$ from $U$ to
$V$ along the $a+5$ bisections. At each fixed relative step the
sum of squared changes weighted by $|K|$ is
$O_r(\int\mu_y(\R)^r\,dy)$. Indeed apply \eqref{energy}
at the corresponding lengths of $J,G$. As $|K|$ halves,
$|J|$ halves and $|G|$ doubles. Thus all the spatial increases
are summable and control the squared changes weighted by child
lengths. At a repeated child and
frequency cell the contributing $|K|$ sum to at most four times
the child length since the chosen $V$ are disjoint there.
Summing by Cauchy--Schwarz over the bisections proves the
polynomial bound. Summing the spatial decay proves \eqref{postiles},
hence \eqref{forest}.
\end{proof}

\section{Summing the packet estimates}\label{sumsect}

\begin{proof}[Proof of Lemma~\ref{direct}]
Write $M=|P_0|$, $B=D^{-1.01}$
and enlarge $L_\rho$ by a constant so $H_{\gamma,\rho}\le L_\rho$.
For dyadic $t>0$, $0<\alpha\le1$, restrict the data in the
spatial variable to
\[
 E_{\gamma,\rho}=\{t\le L_\rho<2t,\quad
            \alpha\le H_{\gamma,\rho}/L_\rho<2\alpha\}.
\]
By \eqref{dirf} and \eqref{dirm},
\[
 \sum_{\gamma,\rho}|E_{\gamma,\rho}|
       \lesssim MB\alpha^{-9/4}t^{-9/5},\qquad
 \inf_K M_1\1_{E_{\gamma,\rho}}\lesssim\min(1,t^{-9/5})
\]
for allowed labels in the second estimate. Choose a maximizing
label per tile for the restricted data, writing $c_P$ for its
coefficient. Put
\[
             L_*=\alpha\min(t,t^{-4/5}),\qquad
             H_*=\alpha^{-1/4}t^{1/5}.
\]
For one label the central size is $O(L_*)$ by Lemma~\ref{oneT}.
In a central tree group the tiles of each label under their
maximal spatial intervals. Their total length over the labels
is $O(B|K_T|)$ by \eqref{list} with the exponent in
Lemma~\ref{direct}. Hence the combined size is $O(\sqrt B L_*)$.

As in Section~\ref{select} group by dyadic density $d$ and
successively halve the central size. For the group with size
bound $\lambda$ the total top length, summed over copies, is
\begin{equation}\label{covers}
 \lesssim M\min\left(
       \min(d^{-1},d^{-s}),\
       BH_*\lambda^{-2}\max(1,(\alpha t/\lambda)^{1/100})\right).
\end{equation}
For the first cover use the same greedy selection in
\eqref{density} with $u=1,s$ and apply \eqref{dirg}.
The second follows from Lemma~\ref{sync} with $b=4\alpha t$,
since $(\alpha t)^2\alpha^{-9/4}t^{-9/5}=H_*$.
Use the shorter cover. On the central tiles use the quadratic
term of $\WW$ and the definition of size, noting that
$p_{\gamma,K,W}\lesssim d$. On the others use the linear term,
$|c_P|\le\lambda |K|^{1/2}$ and \eqref{positiveT}. Thus the
two costs per unit top length are bounded by
\[
          D^{10/9}d^{9/10}\lambda^2,\qquad
          D^{5/9}d\lambda .
\]

In both cases use the first entry of \eqref{covers} to power
$3/4$ and the second to power $1/4$. The sums in $d$ converge
since $3/4<9/10\le1<3s/4$. For $j=1,2$ sum the terms containing $\lambda^j$ over dyadic $\lambda$ up to $O(\sqrt B L_*)$, obtaining a bound
\[
 C M (D^{5/9}\sqrt B)^j H_*^{1/4} L_*^{j-1/2}
            \max(1,(\alpha t/L_*)^{1/400}).
\]
Indeed $j-1/2-1/400>0$ and $B\ge1$. Since
$5/9-1.01/2=91/1800>1/20$, this is at most
\[
        C M D^{1/20}\alpha^{1/4}\min(t^{1/4},t^{-1/4}).
\]
The maxima for the original data are bounded by the sums
of the separate maxima, absolutely convergent by the individual
coefficient bound $O(L_* |K|^{1/2})$. Apply the elementary
inequality following \eqref{oneD}, enumerating $(\alpha,t)$
in increasing order of $|\log\alpha|+|\log t|$. Its polynomial
loss is summable against the displayed decay. This proves
\eqref{dirbound}.
\end{proof}

By Section~\ref{other} this completes the proof of Proposition~\ref{pairprop}
and hence the upper bound in \eqref{sharp}.

\section{Consequences of the finite estimate}\label{applications}

We now apply the upper bound in \eqref{sharp} in
dimensions $2$ through $d$. Put $N_j=2^{2^j}$ for $j\ge0$.

\smhead{Normalized sums}
Let $f_j$ be the projection of $f$ to
$N_{j-1}<|k|_\infty\le N_j$, including the whole first cube for
$j=0$. Since the cutoffs on $f_i$ may be capped at $N_i$,
\[
      2^{-jm}M_{N_j}f\le
        \sum_{i=0}^j 2^{-(j-i)m}2^{-im}M_{N_i}f_i .
\]
Young's inequality on $\ell^2$ and \eqref{sharp} give
\[
 \sum_{j\ge0}2^{-2jm}\|M_{N_j}f\|_2^2
      \lesssim_d \sum_{i\ge0}2^{-2im}\|M_{N_i}f_i\|_2^2
      \lesssim_d \|f\|_2^2.
\]
For $j\ge1$ and $N_{j-1}<N\le N_j$ we have $\log N\asymp 2^j$.
It follows that the square function with terms $2^{-jm}M_{N_j}f$
dominates the supremum in \eqref{normalized} up to a constant.
Since this square function is finite almost everywhere, its terms
tend to zero almost everywhere. This proves \eqref{normalized}.
The same argument with $m$ replaced by $d/2$ and the upper
bound in \eqref{gap} in place of \eqref{sharp} proves
\eqref{classical}.

\begin{proof}[Proof of \eqref{fullweight}]
We remove the largest cutoff first. For a subset
$A\subseteq\{1,\ldots,d\}$ let $S_n^A$ impose the restrictions
$|k_i|\le n_i$ only for $i\in A$, and denote the corresponding
finite maximal operator by $M_N^A$. In particular
$S_n^\varnothing f=f$. By applying \eqref{sharp} on slices,
\[
                  \|M_{N_j}^A\|_{2\to2}\lesssim_d 2^{jm}.
\]
When $|A|=1$ the elementary Dirichlet kernel bound suffices
since $m\ge1$.

Fix $r\in A$ with $n_r=\max_{i\in A}n_i$ and take $j$ least
with $n_r\le N_j$. Let $g_{r,j}$ be the projection of $f$ to
$|k_r|>N_{j-1}$ when $j\ge1$, and $g_{r,0}=f$. Then
\[
 |S_n^A f-S_n^{A\setminus\{r\}}f|
  =|(S_n^A-S_n^{A\setminus\{r\}})g_{r,j}|
  \le (M_{N_j}^A+M_{N_j}^{A\setminus\{r\}})g_{r,j}.
\]
For each $A,r$ the squared $L^2$ norm of the supremum of the
last expression over $j$ is at most a constant times
\[
 \sum_{j\ge0}2^{2jm}\|g_{r,j}\|_2^2
       \lesssim_d\sum_k|\wh f(k)|^2\log^{2m}(2+|k_r|).
\]
Indeed for each $k$ the sum of the weights is geometric up to
the last $j$ with $N_{j-1}<|k_r|$, in addition to the initial
term. Remove the remaining cutoffs in decreasing order and sum
over the finitely many possibilities for $A,r$. This proves
\eqref{fullweight}. Almost everywhere convergence follows by
approximating $f$ in the weighted norm by trigonometric polynomials.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{modulus}]
Put $a_j=\omega(1/N_j)$. By monotonicity, splitting the integral
at $1/N_j$ shows that \eqref{dini} is equivalent to
\begin{equation}\label{modsum}
                        \sum_{j\ge0}2^{2jm}a_j^2<\infty .
\end{equation}
For each $r$ and $N\ge2$, Plancherel gives
\[
 \sum_{|k_r|>N}|\wh f(k)|^2
 \lesssim N\int_0^{1/N}\|f(\cdot+t e_r)-f\|_2^2\,dt
 \le\omega_2(f,1/N)^2,
\]
where $e_r$ is the $r$th unit vector. Indeed the average of
$|e(k_rt)-1|^2$ over this interval is bounded below for $|k_r|>N$.
Summing over $r$ and then over the successive frequency regions
$N_j<|k|_\infty\le N_{j+1}$ proves finiteness of the right side
of \eqref{fullweight} under \eqref{modsum}. This proves sufficiency.

For necessity we use Fefferman's example on a sequence of sets
whose measures need not be bounded below. The point is that
a polynomial of height one on an interval of length $p$ need
only cost $O(\sqrt p)$ in $L^2$. We can multiply by such a
polynomial without changing the choice of the large partial
sum, provided we first separate the frequencies.

Suppose \eqref{modsum} fails. Let $b_j=(a_j^2-a_{j+1}^2)^{1/2}$.
Since $a_j^2=\sum_{l\ge j} b_l^2$, summing in the opposite order
gives $\sum_j2^{2jm}b_j^2=\infty$. Retain only indices with
$b_j\ge 2^{-(m+1)j}$, discarding also finitely many initial terms.
The remaining sum still diverges. On the retained indices choose
$1\le L_j\le j$ tending to infinity so slowly that
\begin{equation}\label{lengths}
       p_j:=\min\{1,2^{2jm}b_j^2/L_j^2\},\qquad
                         \sum_j p_j=\infty .
\end{equation}
For instance take $L_j=l$ on the $l$th successive group of
indices with sum of $2^{2jm}b_j^2$ at least $l^2$.
Each group contributes at least one to \eqref{lengths}.

Let $B_j=\lceil 1/p_j\rceil$ and let
$H_j(t)=K_{B_j}(t-z_j)/B_j$. Then $0\le H_j\le1$,
$\|H_j\|_2^2\le 1/B_j\le p_j$, and $H_j$ is bounded below by an
absolute constant on the interval of length $1/(2B_j)$ centered
at $z_j$. Choose the $z_j$ by placing the intervals consecutively
on the real line and reducing modulo one. By \eqref{lengths}
every point belongs to infinitely many of the intervals.

Set $D_j=4B_j$ and take $Q_j$ to be the largest power of two
with $(C_d+1)D_jQ_j\le N_j$, where $C_d$ is as in
Lemma~\ref{finite}. The restriction on $b_j$ implies
$B_j\lesssim j^2 2^{2j}$, so $\log Q_j\asymp_d 2^j$ for all
sufficiently large $j$. Form the polynomials
\[
        h_j(x)=2^{-jm}L_j H_j(x_1)F_{Q_j}(D_jx),\qquad
                         f=\sum_j h_j ,
\]
where the sum is over retained indices. Since $L_j\le j$, this
defines a real continuous function. We have $\|h_j\|_2\le b_j$
and all the absolute frequency coordinates of $h_j$ are between
$c_dN_j$ and $N_j$. After omitting finitely many indices these
regions are disjoint.

To see that the partial sums are unbounded, take the cutoffs
$a,b$ from \eqref{every} at $D_jx$. Replace every cutoff $n$
in $a,b$ by $D_j n+B_j$, obtaining $\widetilde a,\widetilde b$.
In the first coordinate each frequency $D_j k_1$ has been
replaced by frequencies within $B_j-1$ of it. They are all kept
or all discarded since $D_j=4B_j$. Consequently
\[
 \Delta_{\widetilde a,\widetilde b} f(x)
   =2^{-jm}L_j H_j(x_1)(\Delta_{a,b}F_{Q_j})(D_jx).
\]
The new cutoffs all lie between $c_dN_j$ and $N_j$, decreasing
$c_d$ if necessary, so no other summand contributes. This has
absolute value $\gtrsim_d L_j$ whenever $x_1$ belongs to the
chosen interval. This happens infinitely often for every $x$.

Finally let $1/N_{j+1}\le t\le1/N_j$, allowing $j$ to be an
omitted index. Orthogonality gives
$\|\sum_{i>j}h_i\|_2\le a_{j+1}\le\omega(t)$. If $k$ is the
last retained index at most $j$, Plancherel gives
\[
 \omega_2\left(\sum_{i\le j}h_i,t\right)
   \lesssim_d t\left(\sum_{i\le k}N_i^2 b_i^2\right)^{1/2}
   \lesssim_{d,\omega} tN_k b_k
   \lesssim \omega(t).
\]
For the middle inequality the sum before $k$ is at most
$N_{k-1}^2 a_0^2$, whereas $N_k=N_{k-1}^2$ and
$b_k\ge 2^{-(m+1)k}$. For the last inequality use
$b_k\le\omega(1/N_k)\le\lceil 1/(tN_k)\rceil\omega(t)$.
If no such $k$ exists the first sum is empty.
This completes the proof.
\end{proof}

\smhead{A question of Goginava}
In \cite[Problem 6.1]{G1}, Goginava asks whether the hypothesis
\begin{equation}\label{question}
 \omega_p(f,t)=o\left(\frac{1}{(\log(1/t))^{d/p}
                                  \log\log\log(1/t)}\right)
\end{equation}
suffices for almost everywhere rectangular convergence, for
$1\le p\le2$. At $p=2$ the answer depends on the parity of $d$.
For odd $d=2m+1$ the answer is affirmative since the exponent
$d/2=m+1/2$ suffices in Theorem~\ref{modulus}. For even $d$
take, near zero,
\[
       \omega(t)=(\log(1/t))^{-m}(\log\log(1/t))^{-1/2}.
\]
This is increasing and concave for sufficiently small $t$, so
one may extend it by a constant to obtain a modulus. It satisfies
the little $o$ condition in \eqref{question}, but the integral
in \eqref{dini} diverges. The continuous counterexample satisfies
the stated estimate in $L^2$. Oskolkov's theorem in dimension two
uses the uniform modulus.

For completeness, in odd dimensions \eqref{question} also suffices
for $1<p<2$. Indeed $\|M_N\|_{1\to1}\lesssim_d(\log N)^d$
by the product of the absolute Dirichlet kernel majorants.
Interpolating each linearization with \eqref{sharp} gives
\[
      \|M_N\|_{p\to p}\lesssim_d(\log N)^{(d+1)/p-1}.
\]
The difference between $d/p$ and this exponent is $1-1/p>0$.
To see the implication, choose polynomials $P_j$ of degree at most
$N_j$ in each variable with $\|f-P_j\|_p\lesssim_d\omega_p(f,1/N_j)$.
One can convolve with a product of the normalized squares of
$K_{N_j/2}$, since the first absolute moment in each coordinate is
$O(1/N_j)$ and the modulus is subadditive. Then
\[
 \sum_{j\ge1}\left\|\sup_n|S_n(P_j-P_{j-1})|\right\|_p
 \lesssim_d \sum_{j\ge1}2^{j((d+1)/p-1)}
                  \omega_p(f,1/N_{j-1})<\infty .
\]
The resulting series of rectangular partial sums converges
uniformly in $n$ at almost every point. Each polynomial has
convergent partial sums and $P_j\to f$ in $L^p$, proving the assertion.

\end{document}